\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=0.94in,bottom=0.94in,headheight=15pt]{geometry}
\usepackage{enumitem,amsmath,amssymb,amsthm,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,positioning}
\usepackage{fancyhdr,needspace}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{HTML}{135771}
\definecolor{slate}{HTML}{455361}
\definecolor{amber}{HTML}{A04D1B}
\definecolor{teal}{HTML}{137565}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=teal,pdftitle={A PTAS for Weighted Disk Cover},pdfauthor={Rishikesh Gajjala, Rajiv Raman, Saurabh Ray},
  pdfsubject={A polynomial-time approximation scheme for covering planar points by weighted disks},
  pdfkeywords={weighted disk cover, geometric set cover, approximation schemes, geometric maximum coverage, partial cover, linear programming, sensor lifetime},
  bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\opt}{\mathrm{OPT}}

\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\title{\bfseries A PTAS for Weighted Disk Cover}
\author{Rishikesh Gajjala\\[2pt]\normalsize Pramaana Labs
  \and Rajiv Raman\\[2pt]\normalsize IIIT-Delhi
  \and Saurabh Ray\\[2pt]\normalsize NYU Abu Dhabi}
\ifdefined{/Affiliation (Pramaana Labs; IIIT-Delhi; NYU Abu Dhabi)}\fi
\date{}
\begin{document}
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\newcommand{\tref}[1]{Theorem~\ref{thm:#1}}
\newcommand{\secref}[1]{Section~\ref{sec:#1}}
\newcommand{\lemref}[1]{Lemma~\ref{lem:#1}}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}{\mathcal D}
\maketitle

\begin{abstract}
We give a deterministic polynomial-time approximation scheme for
weighted disk cover in the plane, answering an open question of
Li and Jin. Given a finite set of points and a finite family of
disks with arbitrary radii and nonnegative weights, the algorithm
finds a cover of weight at most $(1+\varepsilon)$ times the optimum
for any fixed $\varepsilon>0$, whenever a cover exists. Previous
results for this general case include a constant-factor approximation
and a quasipolynomial-time approximation scheme.

A disk can be essential in two distant regions. Separating the
regions into independent subproblems can therefore double the cost.
We prove a partition theorem that coordinates the cuts so the
extra cost of using disks more than once is at most $\varepsilon$
times the optimum. Each subproblem needs only a bounded number of
line and circle tests, depending on $\varepsilon$ alone. This lets a
dynamic program enumerate the subproblems.

The same partition theorem gives approximation schemes for budgeted
maximum coverage, partial cover with a fixed number of overlapping
quotas, and maximum sensor lifetime. It also gives a polynomial-size
linear programming relaxation for each fixed accuracy.
\end{abstract}

\section{Introduction}\label{sec:intro}

In \emph{weighted disk cover} we are given a finite set $P$ of points in
the plane and a finite family $\D$ of closed disks. A disk $D$ has center
$c_D$, radius $r_D$ and weight $w_D$, which we also call its price. We
seek a subfamily of minimum total price whose union contains $P$.
We write $\opt$ for this minimum. All input numbers are rational, and
the radii and prices are nonnegative.

For example, the disks can be the service areas of candidate
transmitters, with installation costs unrelated to their ranges.
A geometric partition must contend with two kinds of overlap.
A single point may lie in many disks, even in a minimum cover.
Conversely, one disk may be the only way to cover points in several
widely separated parts of the plane. With arbitrary prices, duplicating
just one such disk across a cut can double the cost of the solution.

\paragraph{Previous work.}
Two special cases admit approximation schemes by different methods.
When all prices are equal, the local search theorem of Mustafa and
Ray~\cite{MR} for hitting halfspaces in three dimensions applies. The
disk $D$ corresponds to the point $(c_D,r_D^2-|c_D|^2)$, and a point
$p$ to the halfspace $2p\cdot x+z\ge |p|^2$ in $(x,z)$-space.
When all radii are equal, Li and Jin~\cite{LJ} combine shifting with
a dynamic program on ordered boundary arcs. They ask whether one can
also obtain a polynomial-time approximation scheme (PTAS) for disks
of arbitrary radii and prices~\cite[Section~10]{LJ}.

For the general problem, Varadarajan~\cite{V} introduced quasi-uniform
sampling for weighted geometric set cover. Chan, Grant, K{\"o}nemann
and Sharpe~\cite{CGKS} refined this method to obtain a constant-factor
approximation for disks. Har-Peled and Lee~\cite{HL} gave a PTAS for
weighted fat objects under a relaxation that allows each object to
expand by a prescribed fraction of its diameter. Mustafa, Raman and
Ray~\cite{MRR} obtained a quasipolynomial-time approximation scheme
for weighted pseudodisks, a class that includes disks. To deal with
high overlap they construct smaller regions inside the objects and
separate these regions. The complexity of the separators in their
recursion can grow with the input size.

\paragraph{Our result.}
We answer the question of Li and Jin affirmatively. The algorithm uses
the disks at their given radii. Let $n=2+|P|+|\D|$, let $N$ denote
the input bit length and let $\exp_j(x)$ denote $j$ iterations of
$x\mapsto 2^x$.

\begin{theorem}\label{thm:ptas}
For every fixed $\eps>0$, there is a deterministic algorithm for
weighted disk cover that reports infeasibility or returns a cover
of price at most $(1+\eps)\opt$. With $q=2+\lceil1/\eps\rceil$, its
running time in bit operations is at most
\[
                n^{\exp_3(q^{O(1)})}\operatorname{poly}(N).
\]
\end{theorem}

The exponent in this bound is triply exponential in a polynomial in
$1/\eps$. It comes from a bound on the size of a subproblem description.
The dynamic program itself has just two operations. It can cover all
the points of a subproblem by one disk, or it can divide the points
between two smaller subproblems.

\subsection{A partition theorem}

A \emph{region} of width at most $b$ is a subset of $P$ specified by
a Boolean function of at most $b$ distinct tests of the form
\[
          \operatorname{sign}\big(a_0+a_1x+a_2y+a_3(x^2+y^2)\big).
\]
We allow real coefficients. A test distinguishes the two sides of a
line or circle and the boundary itself, with constant and degenerate
tests allowed. One region may collect points from several disjoint parts of the plane.

A \emph{partition tree} of width $b$ is a binary tree of nonempty
regions of width at most $b$. Its root is $P$, the two children of
each internal node partition its region, and each leaf is assigned a
disk containing its region. The price of the tree is the sum of the
prices at its leaves. A disk assigned to $k$ leaves contributes $k$
times its price. This convention makes the two children independent.

\begin{theorem}[Partition theorem]\label{thm:tree}
For every $\eps>0$ there is a bound $B=B(\eps)$ with the following
property. Any cover of a nonempty point set $P$ by disks of nonnegative
prices and total price $W$ admits a partition tree of width $B$
and price at most $(1+\eps)W$ using only disks of the cover.
One may take $B\le \exp_3(q^{O(1)})$.
\end{theorem}

The bound applies to the whole description of each region, including
the effect of all earlier cuts. For fixed $B$ there are only
polynomially many such subsets of $P$. Thus it suffices to prove
that one nearly optimal tree exists. The algorithm will find a tree
at least as good without having to reconstruct the geometry of an
unknown optimum. All random choices in the proof serve only to
establish existence.

\paragraph{Applications.}
The guarantee for \emph{every} choice of prices has consequences
beyond minimum cover. Under a fixed budget we can cover at least
$1-\eps$ times the optimum value without exceeding the budget
(\tref{budget}). In the reverse direction we can meet overlapping
coverage quotas in full at cost at most $1+\eps$ times optimal when
the matrix of point values has fixed rank (Corollary~\ref{cor:optimization}).
A distribution over trees gives a polynomial-size linear programming
relaxation for all nonnegative prices (Corollary~\ref{cor:extended}) and a PTAS for
maximum sensor lifetime (\tref{lifetime}). Appendix~\ref{sec:applications}
derives these results from \tref{tree} and the enumeration in \secref{table}.

\subsection{Coordinated cuts}

Consider the unit disks centered at $(x_i,0)$ for distinct $x_i$,
with the two points $(x_i,1)$ and $(x_i,-1)$ for each $i$. Each
point lies in just its own disk. If we make the upper and lower
rows separate subproblems, we pay twice for every disk. Instead, we
can split both rows after the same rank and put the two prefixes
in one child and the two suffixes in the other. The same rule works for any two lists of paired entries in
the same order, even with different spacings (Figure~\ref{fig:pairs}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\sffamily\footnotesize,
 head/.style={anchor=west,font=\sffamily\small\bfseries,text=slate}]
\node[head] at (-.14,3.47) {A split that doubles the cost};
\foreach \i in {0,...,5}{
  \draw[slate!60,line width=.55pt] (1.23+.79*\i,1.58) circle (1.155);
}
\draw[amber,dashed,line width=.95pt] (-.07,1.58)--(6.47,1.58);
\foreach \i/\n in {0/A,1/B,2/C,3/D,4/E,5/F}{
  \fill[ink] (1.23+.79*\i,2.735) circle (1.9pt) node[above=1pt] {$\n$};
  \fill[ink] (1.23+.79*\i,.425) circle (1.9pt) node[below=1pt] {$\n$};
}
\draw[slate!25] (7.08,.08)--(7.08,3.66);
\begin{scope}[xshift=7.70cm]
\node[head] at (-.14,3.47) {Two cuts that preserve the pairs};
\fill[ink!9] (0,2.16) rectangle (4.12,2.86);
\fill[ink!9] (0,.31) rectangle (2.30,1.01);
\fill[teal!8] (4.12,2.16) rectangle (6.35,2.86);
\fill[teal!8] (2.30,.31) rectangle (6.35,1.01);
\draw[slate,thin] (0,2.51)--(6.35,2.51) (0,.66)--(6.35,.66);
\foreach \u/\v/\n/\c in {.42/.40/A/ink,2.08/.84/B/ink,3.52/1.71/C/ink,
 4.45/2.77/D/teal,5.20/4.60/E/teal,5.86/5.87/F/teal}{
 \draw[\c,line width=.8pt] (\u,2.51)--(\v,.66);
 \fill[\c] (\u,2.51) circle(1.85pt) node[above=1pt] {$\n$};
 \fill[\c] (\v,.66) circle(1.85pt) node[below=1pt] {$\n$};
}
\draw[amber,line width=1.2pt] (4.12,2.36)--(4.12,2.96)
  (2.30,.21)--(2.30,.81);
\draw[amber,densely dashed,line width=.65pt] (4.12,2.36)--(2.30,.81);
\end{scope}
\end{tikzpicture}
\caption{On the left the two extreme points of each disk
are private to it. On the right two schematic lists have
the same labels with different spacings. A common cut after
rank three keeps each pair in one subproblem, even though
the physical positions of the two cuts differ.}
\label{fig:pairs}
\end{figure}

For general disks we must first find suitable orders. Even with the
orders in hand, a cut imposed on one list can propagate through many
others. Finally, we have to preserve the effect of earlier cuts as
the lists change.

\paragraph{From disks to ordered lists.}
We start with a fixed cover. The construction proceeds in stages,
called \emph{epochs}, with a decreasing price threshold $d$. In each
epoch we pay for disks of price at least $d$ that are still needed.
For cheaper disks, the cost of duplicating every disk met by a cut
can still be large. We first reduce the overlap among the disks for
which we will pay this cost.

For example, suppose many positive-radius disks contain a point $p_0$. We group them according
to the position of $p_0$ relative to their centers, measured in units
of their own radii. In each group we buy a largest disk $G$, called
a \emph{guard}. If the normalized positions differ by at most
$\lambda$, every other disk $D$ of the group satisfies
\[
               |c_D-c_G|\le r_G-(1-\lambda)r_D.
\]
Thus the part of $D$ that still matters is confined to a thin layer
near the boundary of $G$. We say $D$ is \emph{attached} to $G$.
The actual grouping also uses enlarged copies of disks to control
the cost of cuts at different length scales.

After a local subdivision and a few more purchases, the points
served by attached disks in each part occur in at most two ordered
lists. We represent a disk by a label, which can occur repeatedly.
A cut in a list must correspond to a simple cut in the plane. At a
cut we buy a bounded number of cheap disks to cover points whose
memberships would otherwise be ambiguous.

\paragraph{From lists to subproblems.}
When a disk first has points on two lists, we try to keep those
points together by linking a position on one list to a position on
the other. A group of links in the same order on both lists, up to
reversal, lets us coordinate all its cuts as in Figure~\ref{fig:pairs}.
However, a cut on the second list may force a cut on a third list,
and the chain may even return to the first list at a different
position.

We adapt the method of coordinating orders in Kisfaludi-Bak's
preprint on independent sets of rectangles~\cite{KB}. We construct
$m$ versions of the partition in parallel. Each version groups
intervals of lists into \emph{strips} with a common rank order.
Linked positions that the version accepts have equal rank and are
never divided by a cut in that order while the link is in force.
A version may reject a link, in which case we allow an extra payment
for the disk. We bound the number of intervals in a strip in terms
of $m$ alone. The key estimate is that the mean price of rejected
links is at most $4/m$ times the price of the requests. In particular,
we can afford one such request per disk of the cover.
All versions use the same geographic subdivision. In each version
a subproblem collects points that have stayed together under every
coordinated cut so far.

\paragraph{Changes of order.}
The main geometric issue is that new disks attach in later epochs.
New occurrences can then enter the middle of a list. The proof uses
two different representations of a position. For the geometry, we
assign points to disks by an additively weighted Voronoi diagram and
join each center to its assigned points by straight segments. These
stars are fixed throughout the proof. An entry for a point $p$
uses a marker on the star of a disk that covers $p$. The marker
may differ from $p$ and stays at its original location even after
we remove $p$ from the list. We read the lists along
disjoint curves, called \emph{rails}, in a planar drawing that
includes the stars. Planarity limits both the ways in which a disk
can recur on a rail and the number of groups of links needed between
different rails. A separation in an earlier epoch restricts where a
new star can meet a rail, even if some of the original points have
since been covered. For the rank orders, we need only a designated
position on each list. Its numerical coordinate can change when
we transfer links to shorter lists.

\paragraph{Two bounds on the cuts.}
The price analysis and the width analysis require different counts.
A geometric operation costing $O(d)$ is affordable only if the sum
of the thresholds over all such operations is small. We choose the
thresholds by averaging over price scales. Before attaching a disk,
we flag it if it splits or comes close enough to a cut to require
special treatment. For disks that were never flagged and whose
entries have stayed on a single list, the second threshold bounds
the total price of labels spanning any one gap. We count repeated
splits separately.
An argument based on squared prices controls how many
geometric descriptions we need within a single subproblem. This
local bound is essential even when the total cost of the cuts is
negligible.

\paragraph{Organization.}
\secref{table} derives \tref{ptas} from \tref{tree}.
Sections~\ref{sec:matching} and~\ref{sec:account} give the two
combinatorial ingredients, coordination of orders and bounds on
repeated charges. On a first reading one can use their lemma
statements and go on to the geometry.
Sections~\ref{sec:mesh}--\ref{sec:cuts} construct the lists, the
drawing and the physical cuts. Sections~\ref{sec:past}--\ref{sec:align}
control insertions and transfer the links. Sections~\ref{sec:prices}
and~\ref{sec:finish} choose the thresholds and complete the proof of
the partition theorem.

\section{The dynamic program}\label{sec:table}

\begin{proof}[Proof of \tref{ptas} assuming \tref{tree}]
The empty family covers the empty point set. For $P\ne\varnothing$,
we first check that every point belongs to some disk. We enumerate
the nonempty regions of width at most $B$ as described below. For
each such region $U$, in order of increasing cardinality, we compute
\[
 F(U)=\min\Big\{\min_{D\supseteq U}w_D,\ 
          \min_{U=V\mathbin{\dot\cup} V'}\big(F(V)+F(V')\big)\Big\}.
\]
Both children must occur in the table, and an empty minimum is
$+\infty$. The two alternatives correspond to the two possible types
of root. Thus $F(U)$ is the minimum price of a partition tree for
$U$ of width at most $B$. We recover a minimizing tree for $P$ and
return its distinct leaf disks. Their total price is at most $F(P)$,
which is at most $(1+\eps)\opt$ by \tref{tree} applied to an optimal
cover. A tree for $P$ has at most $|P|$ leaves.

\paragraph{Enumerating tests.}
For $p=(x,y)$ let $\ell_p=(1,x,y,x^2+y^2)$. We seek all possible
signs of a linear functional on this list of vectors. We try every
basis of their span drawn from the list and every assignment of
values in $\{-1,0,1\}$ to the basis vectors. Each assignment specifies
a unique functional on the span, including for point sets of
deficient rank.

To see that this gives every realizable sign pattern, consider a
functional realizing it. After scaling it by a positive factor, every
nonzero value has magnitude at least one. Call a vector tight if
its value is $0$ or $\pm1$. If the tight vectors do not span, we can
perturb the functional in a direction vanishing on them and decreasing
the magnitude at some other vector. We stop at the first new equality
of magnitude one. This preserves all signs and increases the rank of
the tight vectors. Repeating until they span gives one of the
assignments tried above. The number of tests is therefore $O(|P|^4)$,
and we obtain them by rational linear algebra in dimension at most four.

\paragraph{Enumerating regions.}
For a tuple of $B$ tests, it suffices to enumerate subsets of the
sign patterns that occur on $P$. There are only $O(B^2)$ of these.
After coincident curves are identified, each new line or circle
meets the preceding curves at $O(B)$ points. The arrangement
therefore has $O(B^2)$ faces of all dimensions, and all tests are
constant in sign on each face. Isolated point tests add at most
$B$ exceptional points. Tests with constant sign need no subdivision.
This gives at most $2^{O(B^2)}|P|^{4B}$ regions.

\paragraph{Running time.}
We represent each region by its incidence vector on $P$ and try all
triples of regions for the recurrence. Scaling prices by the product
of their denominators makes every finite table value a sum of at
most $|P|$ integers with $O(N)$ bits each. The full computation takes
\[
       2^{O(B^2)} n^{12B+O(1)}\operatorname{poly}(N)
\]
bit operations. This gives the bound in \tref{ptas} since squaring
$\exp_3(q^{O(1)})$ preserves that form. For a fixed sufficiently
large absolute integer $c$ we may use $B=\exp_3(q^c)$, evaluating
the bound only up to $|P|$. If it reaches $|P|$, we can run the
recurrence on all subsets instead. Singleton regions require just
one test each, so all subsets then have width at most $B$.
\end{proof}

\paragraph{Converting a construction into a tree.}
It will be convenient to describe steps that buy several disks at
once and pass subsets of the remaining work to several children.
Suppose a step uses at most $b$ purchases and at most $b$ disjoint
children, with the parent and children of width at most $b$. The
purchases must cover every point outside the children. They may
also cover points in the children. We split off the children one at
a time, then do the same for the remaining points covered by each
purchased disk in turn. Each remainder is described by the parent
tests, at most $b^2$ child tests and at most $b$ disk tests. Omitting
empty pieces and unary divisions gives a binary tree of width at most
$b^2+2b$ without increasing the price.

\paragraph{Zero prices.}
It suffices to prove \tref{tree} for positive prices. In the given
cover replace each zero price by $1/j$ and apply the positive-price
case for each positive integer $j$. The width bound is independent
of $j$. There are only finitely many possible trees, since regions
are subsets of $P$, leaves use disks of this cover, and every split
has two nonempty children. One tree occurs for infinitely many $j$.
Taking the limit along this subsequence proves the bound at the
original prices, even if the cover has price zero.

\paragraph{Conventions for the existence proof.}
Starting with the positive-price cover in \tref{tree}, we fix an inclusion-minimal
subcover, called the \emph{witness}, and henceforth write $W$ for
its price. This can only strengthen the desired bound. We increase
its radii slightly and independently, preserving every incidence on
$P$ and making all comparisons of $r_D-|p-c_D|$ at each $p\in P$
strict. This is possible because the input is finite and every
nonincidence has positive slack. These changed radii are used only
in the proof. Returning to the input radii preserves all leaf
assignments.

\section{Coordinating cuts in ordered lists}\label{sec:matching}

Our first lemma concerns lists whose orders are known. We would
like to give linked positions the same rank, so that every cut
between ranks respects every link. There are two obstructions.
A chain of links can run through arbitrarily many lists, and a
chain that returns to its starting list can change the position
there. We control the first obstruction by omitting a few links
and the second by analyzing the return map.

We adapt the strip construction of Kisfaludi-Bak~\cite[Lemmas
4.1--4.3]{KB}. The property of old links proved there in Lemma~4.1
enters below as a hypothesis on changes of lists. We verify this
hypothesis for disks in \secref{align}. The path construction and
the order within a strip follow Lemmas~4.2 and~4.3 of that work.
We give the argument for weighted requests, allowing decreasing
returns and cuts into slabs before a change of lists.

\subsection{Links and ranks}

A \emph{track} is a bounded real interval. At each position there
are two \emph{ports}, one on either side of the track. A link joins
two ports. The links form a matching, specified by strictly monotone
bijections between disjoint intervals of ports. We allow both
orientations and singleton intervals. A walk follows a link, crosses
to the opposite port at the destination and repeats. Its length is
the number of links traversed. A starting port determines the walk
up to the choice of when to stop.

In one step we first restrict the old maps and move their domains
and images by strictly monotone interval bijections, without copying
any port. A passage through an old position may break. The following
\emph{transfer condition} rules out new passages between old links.
\begin{quote}
If both ports at a new position carry old links, they came from
opposite ports of a single old position.
\end{quote}
We then insert maps on free ports. At insertion we may request
finitely many links of a map and give them nonnegative weights.
A request lasts as long as its link remains. The intervening links
serve to interpolate between requests.

A \emph{row} is a subinterval of a track. We partition tracks into
rows and group rows into \emph{strips}. Each strip has a rank order on
its positions, with ties allowed. A \emph{slab} consists of an interval
of ranks, including all positions at each of those ranks. We count
tracks, intervals and maps in a description, including the pieces
needed to specify changes. We need no bound on the number of
breakpoints internal to a monotone bijection.

\begin{lemma}\label{lem:match}
For every integer $m\ge2$ there are $m$ versions of the strip
partition with the following properties at every step.
\begin{enumerate}
\item Each version accepts or rejects each request at insertion.
The two positions of an accepted request stay tied in one strip
while the request lasts. The weight rejected at a step, averaged
over the versions, is at most $4/m$ times the new weight.
\item Each strip has $O_m(1)$ rows, each tie has $O_m(1)$ positions,
and every prefix meets each row in $O_m(1)$ intervals.
\item If the old descriptions and the input changes have total size
$z$, the new descriptions have size $O_m(z)$. Before transfer we may
divide old strips into slabs at a cost of $O_m(1)$ per cut and
process the slabs separately.
\end{enumerate}
\end{lemma}

\begin{proof}
An ordinary strip is a path of rows parametrized monotonically by
the same interval. Successive rows are linked at equal parameter,
which we take as rank. Thus a cut in the parameter divides all
the rows at once. Each path has two free ends, even when it consists
of a single row. A map between parts of the ends of distinct paths
joins the corresponding restrictions into one path after a monotone
change of parameter. We first describe what replaces this operation
when the two ends belong to the same path.

\paragraph{Increasing returns.}
A new map between the ends of a path induces a return $\phi:I\to J$
on the parameter interval. We will close a central portion of the
path and subdivide the rest so that every remaining link joins
distinct paths. Let $a=4m$.

Suppose first that $\phi$ is increasing. It extends to an increasing
homeomorphism of the line by linear continuation beyond the endpoint
limits, or by translation in the singleton case. In each open component
of the complement of the fixed set we choose one point and iterate
the extended map in both directions. We can start at the midpoint
of a bounded component, at distance one from the endpoint of a
half-line, or at zero on the whole line. The half-open intervals
between consecutive iterates fill the component, since a limit in
its interior would be a fixed point. In left-to-right order, the
return shifts their indices by one in one direction or the other.

We group these intervals into blocks of $a$ consecutive indices,
choosing the starting residue uniformly modulo $a$ and using the
same residue for every component (Figure~\ref{fig:return}).
Each fixed point forms its own block. The whole blocks contained
in $I\cap J$ have an interval as their union. The restriction of
the path to this interval forms a single \emph{cyclic strip}.
Among return links touching this strip we discard those crossing a
block boundary. Each requested link has probability at most $1/a$
of being discarded.

The blocks retain their left-to-right order. Within a moving block,
the iterates of $\phi$ identify the $a$ intervals with a common
parameter interval. This parameter serves as rank within the block,
so all internal links have tied ends. A prefix consists of whole
blocks and at most $a$ intervals of one more block. The description
requires only the return, the block convention and the outer endpoints.

At most two partial blocks meet the overlap outside the cyclic strip.
We separate their elementary intervals in the overlap and split off
the source-only and target-only intervals. This takes $O(a)$ cuts.
Every pending return link now joins distinct pieces, also when
$I\cap J$ is empty.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.74cm,y=.70cm,>=Latex,font=\sffamily\footnotesize]
\node[anchor=west,text=slate] at (-.6,3.5) {An increasing return on a moving component};
\foreach \j in {0,...,11} {
 \pgfmathtruncatemacro{\a}{mod(floor(\j/4),2)}
 \ifnum\a=0\def\shadeA{ink!10}\def\inkA{ink}\else\def\shadeA{teal!13}\def\inkA{teal}\fi
 \draw[fill=\shadeA,draw=\inkA] (\j,.4) rectangle ++(1,1.0);
 \draw[\inkA,thick] (\j+.33,.47) -- ++(0,.86);
 \fill[\inkA] (\j+.33,.9) circle (.062);
}
\foreach \j in {0,1,2,4,5,6,8,9,10} {
 \draw[slate,-{Latex[length=1.6mm]}] (\j+.33,1.55) to[out=74,in=106] (\j+1.33,1.55);
}
\foreach \j in {3,7} {
 \draw[amber,densely dashed,-{Latex[length=1.6mm]}] (\j+.33,1.55) to[out=74,in=106] (\j+1.33,1.55);
 \draw[amber,line width=.9pt] (\j+.72,1.9)--(\j+.94,2.15) (\j+.72,2.15)--(\j+.94,1.9);
}
\foreach \j in {0,4,8} {
 \draw[slate,decorate,decoration={brace,mirror,amplitude=4pt}] (\j+.05,.22)--(\j+3.95,.22);
}
\node[text=ink] at (2,-.35) {one tied rank};
\node[text=teal] at (6,-.35) {next block};
\node[text=ink] at (10,-.35) {next block};
\node[text=amber] at (6,2.75) {deleted};
\draw[amber,thin] (5.17,2.72) -- (4.11,2.18) (6.83,2.72) -- (7.60,2.18);
\end{tikzpicture}
\caption{The schematic uses equal elementary intervals and
blocks of length four. The proof uses $4m$ intervals per block. A return transports the indicated
coordinate within each block. The four points in one
block are tied. The column positions in different blocks
have distinct ranks. Only the dashed returns are cut.}
\label{fig:return}
\end{figure}

\paragraph{Decreasing returns.}
For a decreasing return we use a decreasing extension and split at
its unique fixed point, treating the singleton separately. The part
mapping the lower half to the upper joins two restrictions of the
path. A return within the resulting doubled path is a restriction
of $\phi^2$ and is therefore increasing. We apply the preceding
construction to it. Since only the doubled path uses both halves,
all remaining maps join distinct pieces.

\paragraph{Transferring old links.}
The matching common to all versions specifies which ports are
occupied, even when a version has omitted a link. In each version
we subdivide the path parameter wherever the old path can change.
The marks are the boundaries of changes at either end of a map,
breaks in passages and slab boundaries. For a map restricted at both
ends we intersect the two restrictions, marking the ends of each
resulting interval and their mates. To find passage breaks we overlay
the two families of occupied port intervals on each destination track.
On every overlap the inverse relocations agree by the transfer
condition. The intervals on each side are disjoint, so the overlay
adds only linearly many endpoints. Pulling the marks back to all
rows divides the path into parts on which we can break it at every
lost step or passage. Where a passage breaks we make separate end
rows as needed. Conversely, where two parts meet in a new row, at
most one old port is used unless the two parts were already joined
through that position. This is precisely the transfer condition.
Singleton cuts handle endpoint conventions.

On a cyclic strip, we open each moving block that contains a mark
or a slab boundary. Its retained links form a path on $a$ copies
of the original path, and a cut at a rank respects all ties on this
path. On each remaining interval of whole blocks the status of
every step is constant. For the closing map, the marks record
occupancy changes at both ends. Since a whole block contains an
internal pair, the two ends are either both retained throughout or
both lost.

An intact circuit keeps its original parameter, blocks and ranks.
Only the maps to its rows change. If the return has
disappeared we have an ordinary path to transfer. The remaining
case is a break elsewhere in the circuit with the return still
present. We then use the return on the same unmarked interval of
the old slab, restoring even the links previously suppressed
between its blocks. The return joins distinct broken pieces, so
each resulting path traverses it at most once. For a decreasing
return we use the doubled representation throughout. These are the
only restorations. A rejected request stays rejected and every
surviving accepted request remains tied.

For the length bound we need to compare walks before and after
transfer. We call a walk \emph{available} if it lies on a path,
or if it runs in a cyclic strip for at most $a$ circuit lengths.
In the latter case we allow the full return before interblock
deletions and count a doubled circuit at its doubled length.
Every available walk after transfer lifts to a previously available
walk. In particular an opened block uses at most $a$ copies of the
path. The lift of its ports is the same for all versions. Once we
bound the lengths of paths, this transfer uses only a bounded number
of pieces per description or mark.

\paragraph{Inserting new maps.}
Every free port for an insertion lies at a path end in each version,
since intact circuits occupy both ports in the common matching.
At each end of each new link, we consider the old path starting
through the \emph{other} port. We omit the link in a version where
this path is longest, breaking ties by version index. The two ends
therefore cause at most two omissions. Overlaying the subdivisions
of the versions on each new map gives intervals on which these
choices are constant.

Each version now has $r_0=\lceil\log_{4/3}m\rceil$ rounds to
incorporate the remaining maps. At the start of a round we split
paths at endpoints of pending intervals on either end. Each piece
has at most one return, since each end belongs to at most one
pending interval. Maps on a single end already join distinct pieces.
After processing the returns and setting aside the cyclic strips,
we apply the random contraction used for paths
(cf.~\cite[Section~III-A]{AGS}). We choose one end of each remaining
path independently and uniformly and join a pending link if both
of its ends are chosen. The joins are disjoint in each path
parameter. A cut splits at most one map on each port. On a map that
is still pending it suffices to record the image of the cut until
the next round.

Let $p_i$ be the pending weight at the start of round $i$ in a
version. Averaging gives residues for which the return loss is
$l_i\le p_i/(4m)$ and end choices that incorporate at least one
quarter of the remaining pending weight. In particular,
\[
          p_{i+1}\le 3p_i/4,\qquad m l_i+p_{i+1}\le p_i.
\]
The first inequality bounds the weight still pending after $r_0$
rounds by $1/m$ of the new weight. We reject these requests.
Summing the second inequality bounds the total return loss by
the same amount. The initial omissions cost another $2/m$ on
average, which proves the claimed bound.

\paragraph{Path length.}
The reason for omitting a link where the old path is longest is
that a long old part of a new walk must then occur in an additional
version. More precisely, with $A=1+(a+1)4^{r_0}$ we claim that
a walk $P$ available on the same ports in $j\ge1$ versions satisfies
\[
                         1+|P|\le A^{m-j}.
\]
The claim holds initially and is preserved by the common lift at
transfer. When two paths join, the number of new links plus one
on the joined path is the sum of these quantities on its two parts.
A round allows at most a doubling followed by one more join,
including the work for closure. Allowing $a+1$ circuits to account
for a partial initial traversal, an available walk therefore has
at most $A-1$ new steps.

If $P$ contains no new step, the old bound applies directly.
Otherwise let $R$ be a longest run of old steps and consider an
adjacent new step. The version that omitted this step at the
junction lies outside the $j$ versions. Its old path from the
junction was at least as long as $R$, and hence contained the
same run by uniqueness of the walk. Thus $R$ lifts to $j+1$ old
versions. If $R$ is empty, it suffices that $j<m$. In either case
\[
             1+|P|\le A(1+|R|)\le A\cdot A^{m-j-1}.
\]
This proves the claim by induction on the steps of the construction.
In particular all path lengths, tie sizes and prefix bounds,
including the intermediate ones, are at most $m^{O(m)}$. The
interval subdivisions in each round increase description size by
a factor bounded in terms of $m$, as required.
\end{proof}

\section{Bounds on repeated charges}\label{sec:account}

A disk can remain in the construction for many epochs. Bounding
the charge in each epoch by the price of the surviving disks would
therefore be too expensive. We give three estimates that account
for an object's entire history. The first two concern groups of
objects with a common point, in the plane or in an ordered list.
The third bounds the cost of copying a label when a list splits.

\subsection{Groups at decreasing thresholds}

An \emph{epoch} is one refinement at a new price scale. At each
epoch we observe disjoint groups of weighted objects. We write
$m(C)$ for the total weight of group $C$ and $V$ for the sum of
the weights of all objects at introduction. Objects may disappear.
For the purpose of this count a restart is a fresh introduction.

Given thresholds $s_i$, our goal for each integer $p\ge0$ is the bound
\begin{equation}\label{eq:tail}
 \sum_i\ \sum_{C:\,m(C)\ge 2^{-p}s_i}m(C)=O((1+p)V).
\end{equation}
At $p=0$ this bounds the work triggered by large groups. For groups
of weight at most $s_i$ we also obtain
$\sum_{i,C}m(C)^2/s_i=O(V)$, by summing the bounds for
$2^{-p-1}<m(C)/s_i\le2^{-p}$ with multipliers $2^{-p}$.

These squares will bound the work inside a single part. At a fixed
epoch, suppose we take groups successively by maximum remaining
weight, allowing singletons. We give each member $e$ of a selected
group $C$ a mark of mass $w_e m(C)$. The total mass is
$\sum_C m(C)^2$. Moreover, any possible group $H$ in a subfamily
receives mass at least $m(H)^2/2$ on its members. When we take $e$,
the remaining members of $H$ are still a possible group, so $m(C)$
is at least their weight. Summing over $e\in H$ counts every
unordered pair in $H$ at least once, including the diagonal.

\begin{lemma}[Objects containing a point]\label{lem:items}
Objects have fixed supports and belong to individual parts. The
objects of a group belong to one part and have a common point in
their supports. After selection at epoch $i$ every possible
remaining group weighs at most $d_i$. Suppose $s_i\le d_i$,
$32d_{i+1}\le s_i$, and the continuing members of one group,
without restarts, occupy at most $2^r$ parts after $r$ refinements.
Then \eqn{tail} holds for groups observed before or after selection.
\end{lemma}

\begin{proof}
Call the appearances on the left of \eqn{tail} counted. For each
object we set aside the first $k=p+8$ epochs starting at its first
counted appearance. These cost at most $kV$ in total. We charge
each later counted appearance to the object's first counted group
$C$, say at epoch $i$.

At epoch $i+r$, for $r\ge k$, the continuing members of $C$ weigh
at most $2^r d_{i+r-1}$ in total. They still contain the common
point, and the preceding selection bounded their weight in each
part. Summing over $r\ge k$ gives at most
$64\cdot2^{-k}s_i\le m(C)/2$. Thus all later appearances cost at
most half the left side of \eqn{tail}, proving the bound.
\end{proof}

\subsection{Nested intervals}

For the second estimate the objects are letters in a word with no
subsequence $abab$ for distinct letters $a,b$. The spans from first
to last occurrence are therefore nested or disjoint. In $aba$
we say that $a$ \emph{encloses} $b$. The two occurrences of $a$
bracket every occurrence of $b$. A refinement deletes occurrences,
cuts a word into intervals, possibly reverses individual intervals
and inserts new letters. Each resulting word has at most one source
and must still satisfy nonalternation.

For now a letter retires when it splits across words. A group
consists of letters spanning a common gap, or of a single letter.
The letters in a group are ordered by enclosure. The \emph{depth}
is the maximum weight of such a group.

\begin{lemma}[Letters spanning a gap]\label{lem:gap}
At epoch $i$ we observe groups of letters of individual weight at
most $s_i$. After the cuts of this epoch the depth is at most
$U s_i$, where $U\ge1$ and $16U s_{i+1}\le s_i$. Suppose that for
each group $C$ observed at $i$ and each $r\ge1$, the letters born
at $i+r$ that ever enclose a member of $C$ have total weight at most
\begin{equation}\label{eq:new}
                         J\,2^r s_{i+r-1}.
\end{equation}
Then \eqn{tail} holds with a constant depending only on $J$.
\end{lemma}

\begin{proof}
We first bound the contribution of letters already present when
$C$ is observed. For the analysis we can give occurrences permanent
positions on a line. We concatenate the children in the order and
orientation of the parent, placing new occurrences in gaps. This
preserves the old subsequence and the depth bound, since a live
letter occurs in just one word. Each group $C$ observed at $i$ has
a fixed position, its common gap or its singleton position. At
$j\ge i+2$, the letters present at $i$ that enclose members of $C$
at $j$ have total weight at most
\[
           U s_{j-1}\le 16^{1-(j-i)}s_i.
\]
Their surviving brackets surrounded all occurrences of the enclosed
letter at $i$, so they still straddled the fixed position after the
cuts at $j-1$.

Let $Y$ be the left side of \eqn{tail}, and again call its groups
counted. For each letter $b$ let $i_b$ be its first counted epoch
and $C_b$ its group there. As before, we set aside the appearances
in the first $k$ epochs starting at $i_b$, this time with
$k=p+20+\lceil\log_2(1+J)\rceil$. They cost at most $kV$.

Consider the remaining letters in a counted group $D$ at epoch $j$.
If a remaining $a$ encloses a remaining $b$ and was present
at $i_b$, we charge $a$ to one
such $C_b$. We make these charges simultaneously. For a fixed
$C_b=C$ at $i$, disjointness of the groups at $j$ and the preceding
display bound the total charge for $j\ge i+k$ by
$32\cdot2^{-k}s_i\le m(C)/16$.

Among the letters of $D$ left after these charges, birth epochs
increase strictly from inside out. If any remain, let $b$ be the
innermost, give it index zero and put $i=i_b$. Every outer letter
was born at some $i+r$ with $r>0$. We give it index $r$, so that
all indices are distinct. The letters of weight below
$2^{-p-r-5}s_j$ at their respective indices sum to at most
$m(D)/16$ by a geometric series.

A letter can have weight between $2^{-h}s_j$ and $s_j$ in at most
$h+1$ epochs, since the thresholds at least halve. Thus the
remaining appearances with $r<k$ cost at most $(p+k+6)V$.
For fixed $C=C_b$ at $i$ and $r\ge k$, \eqn{new} bounds the total
weight of the distinct letters of index $r$. Each contributes at
most $p+r+6$ times at that index. Summing gives at most
\[
  16 J s_i\sum_{r\ge k}(p+r+6)8^{-r}
                 \le128J\,2^{-k}s_i\le m(C)/16 .
\]
In total $Y\le kV+(p+k+6)V+3Y/16$, proving the lemma.
\end{proof}

\subsection{Repeated splits of a letter}

Some labels must remain in every child in which they occur. For
these labels we replace the retirement rule by a condition on the
history of an enclosed letter. We count a split whenever the
letter survives in at least two children.

\begin{lemma}\label{lem:repeat}
At a refinement step $v$ with $k_v$ children, every splitting letter
has weight at most $d_v$. Each letter $a$ has a set $P_a$ of steps
on the path preceding its birth. Whenever $a$ encloses $b$, suppose
all earlier splits of $b$ on this path belong to $P_a$, with at
most one exception. The sum, over all steps and letters, of the
weight of a letter for each extra nonempty child is
\[
 O\left(\sum_v k_v d_v+\sum_a w_a(1+|P_a|)\right).
\]
\end{lemma}

\begin{proof}
Two letters that split together have disjoint spans in each child
where both survive. Otherwise one would enclose a letter that also
occurs outside the child. For a letter reaching at least three
children, we mark all but its first and last incidences. A child
cannot receive two marks. Given two marked occurrences in the
child, an earlier occurrence of the second letter and a later
occurrence of the first would form an alternation. Since a degree
of at least three is at most three times the number of marks, these
degrees sum to at most $3k_v$.

We give a letter credit $7,3,1,0$ times its weight after respectively
$0,1,2,\ge3$ splits on its path. For each of the first three binary
splits the credit pays for the extra child and the credits of both
children. At higher degrees we pay for the split and the new credits
directly from the preceding degree bound.

It remains to pay for a binary split of $b$ with at least three
earlier splits. Suppose first that no other splitting letter $a$
encloses $b$ with $w_a\ge w_b/2$. We charge the gap after the first
child containing $b$. All letters charging a single gap span it and
hence are nested. Their weights more than double from outside in,
for a total of at most $2d_v$.

Otherwise we choose such an $a$. No split of $b$ can intervene
between the birth of $a$ and the present enclosure, since the
surviving brackets of $a$ already surrounded every occurrence of
$b$. At least two earlier splits $u,u'$
of $b$, in that order, belong to $P_a$. We charge $w_b\le2w_a$ to
$(a,u)$. A fixed pair of letters splits together with enclosure
at most once, since divergence into different branches already
requires a joint split. All letters $b$ charging $(a,u)$ had
disjoint spans in the child of $u$ leading to the birth of $a$.
Only the two extreme spans can split again along that path before
this birth. Each intermediate span stays between two occurrences
that survive to the birth. The required second split $u'$ therefore
limits the charge to $(a,u)$ to $4w_a$.
\end{proof}

\section{Guards and a mesh at one price scale}\label{sec:mesh}

We now turn to the geometry of a single epoch. Three partitions
occur in the proof. It is useful to distinguish them at the outset.
\begin{itemize}
\item The \emph{atoms} are geographic. In one epoch we refine
each incoming atom by a mesh of polygons and square rings, called
\emph{charts}. Each chart is divided into panels with at most two
ordered sides. Cuts divide panels into zones and eventually into
the atoms for the next epoch. Each atom has a unique parent.
\item The \emph{slabs} come from \lemref{match}. In each version
the strips join intervals of zones, possibly in distant atoms.
Within each outgoing atom, at most one line, called a \emph{mask},
is needed to assign points to the current slabs.
\item The \emph{pieces} are the subproblems. In a given version
let $S_j(p)$ be the slab of a surviving point $p$ in epoch $j$.
The piece of $p$ after epoch $i$ consists of the surviving points
in $\bigcap_{j\le i} S_j(p)$. Thus two points in distinct pieces
cannot merge. We will show in \secref{masks} that at most three
mask lines from the entire history matter inside an atom.
\end{itemize}

In this section we work in one incoming atom, a portion of the
plane restricted by earlier tests and purchases. Initially there
is a single bounding square. A purchase removes all points covered
by the disk in the specified part. We call the remaining points
\emph{demands}. A disk of the witness is \emph{free} in an atom
if it covers a demand there and has been neither purchased nor
attached to a guard along this lineage.

We fix a threshold $d$. The precise order of the purchases and
the choice of $d$ are given in \secref{prices}. Once the disks due
at this threshold have been purchased, the geometry will require
only disks of price below $d$ and guards already paid for.

\subsection{Reducing overlap}

To control cuts of different lengths we associate with each free
disk $D$ a sequence of concentric disks called \emph{items}. The
accounting weight $v_D\ge w_D$ of $D$ is initially $w_D$. The
radii and weights of its items are
\[
              t=2^k r_D,\qquad v_{Dt}=v_D\sqrt{r_D/t},
                    \qquad k=0,1,\ldots .
\]
The first item is the actual disk and the total item weight is
less than $4v_D$. We truncate the sequence beyond a sufficiently
large constant times the root diameter plus the largest radius.

As long as the remaining items containing some point $q$ have
total weight at least $d$, we take all of them as a group and
remove them. The mesh will use a \emph{site} at $q$ of size
$t_{\min}/B_0$, where $t_{\min}$ is the smallest radius in the
group and $B_0$ is a large constant. An item removed in this way
never returns in this lineage. Once grouping is complete we retire
all remaining items of disks whose first items were taken.

For the actual disks in each group, the vectors $(c_D-q)/r_D$
lie in the unit ball. We partition the vectors into classes of
diameter at most $\lambda$, buy a largest disk $G$ in each class
as its guard, and attach the other disks of the class to $G$
unless already purchased. This uses $O_\lambda(1)$ guards per
group. Each guard contributes a site at $c_G$ of size $r_G/B_0$.
Subtracting the two normalized vectors gives
\begin{equation}\label{eq:guard}
 r_D\le r_G,\qquad |c_D-c_G|\le r_G-(1-\lambda)r_D .
\end{equation}
Write $n_D(p)=(p-c_D)/|p-c_D|$ and $f_D(p)=r_D-|p-c_D|$.
The triangle inequality gives $f_D\le f_G+\lambda r_D$ everywhere.
For $p\in D\setminus G$, projection on $n_G(p)$ gives
\begin{equation}\label{eq:normal}
 |p-c_D|\ge(1-\lambda)r_D,\qquad |n_D(p)-n_G(p)|\le 2\sqrt\lambda .
\end{equation}
Thus on the part of $D$ outside its guard the two outward normals
are nearly parallel. The mesh makes the guard large enough for
this direction to vary little within each chart.

\subsection{Charts and scales}

An ordinary \emph{chart} is a convex polygon of bounded complexity
in a square of diameter at most $s$. A ring chart is the region
between concentric squares of half-sides $a,S$ with $S>100a$.
In the ordinary case the local scale $u(p)$ and the outer scale
$s_*$ both equal $s$. In a ring of center $o$ they are $|p-o|$
and $S$, respectively. We refine the containing chart of the atom
before applying the restrictions from its earlier tests.

We choose small positive absolute constants in the order
\[
 \alpha=10^{-4},\qquad K\ll\alpha,\qquad \xi\ll K,\qquad
 \rho=\gamma^{1/4}\ll\xi,\qquad \sqrt\lambda\ll\gamma .
\]
The notation $\ll$ allows us to take the smaller quantity as small
as needed after fixing the larger one. In particular,
$\rho\ll (K/200)^2$. The constants for angles and cut shapes below
can all be fixed before the mesh. We take $\omega\ll\alpha$, then
$\Lambda$ sufficiently large for these constants, and finally
$B_0$ and $C_0$ successively large. These choices are independent
of the prices. A site off the demands can be given \emph{negligible}
positive size, smaller than its distance to every demand divided
by $B_0\Lambda^4$.

\begin{lemma}[Mesh]\label{lem:mesh}
With $g$ sites we can refine the parent into $O(1+g)$ charts.
Outer and local scales do not increase. In a new ordinary chart
no site of size at most $\Lambda s/B_0$ lies within $\Lambda^2s$
of the chart. For a ring, sites of size at most $\Lambda S/B_0$
are farther than $\Lambda^2S$ from its center or within
$a/\Lambda^2$ of it with size at most $a/(\Lambda^2 B_0)$.
A child of a ring either remains a ring about the same center or
has diameter and local scale at most $\omega|p-o|$ at every demand
$p$ in it.
\end{lemma}

\begin{proof}
We first build a square mesh. A long sequence of scales around
one cluster of sites could give too many squares. We will replace
the middle of each such sequence by a ring.

If the parent is a ring, we add a negligible site at its center.
At dyadic scale $h$ let $X_h$ consist of the sites of size at most
$h$, and let $N_h$ be the union of grid squares of side $h$ at
maximum-norm distance at most $C_0 h$ from $X_h$. We tile
$N_h\setminus N_{h/2}$ with squares of side $h/2$. Our starting
scale is $h_0\in[s_* /(200 C_0),s_* /(100 C_0)]$, using the
parent's outer scale. Squares of side $h_0$ fill the outside up to
a frame containing the parent and $N_{h_0}$. Sites farther than
$10s_*$ can be ignored. The construction ends when $N_h$ is empty.

For each ordinary square we set $s$ to four times its side length.
We may expand each side outward by up to $1/50$ of this length.
The distance from $X_{h/2}$ and the choice $B_0\gg\Lambda$ give
the asserted clearance even after expansion. Intersecting expanded
squares have comparable sizes because $N_{h/2}$ has a buffer of
width $(C_0/2-1)h$ inside $N_h$. A packing argument therefore
bounds the number of neighbors of each square by an absolute
constant.

\paragraph{Counting the layers.}
A component of $N_h$ is \emph{simple} if its sites all persist
at $h/2$, have diameter less than $h/100$, and lie farther than
$100 C_0 h$ from the other sites of $X_h$. Such a component has
one child with the same sites. Each square in a nonsimple layer
lies within $O(C_0 h)$ of a departing site or of two sites at
distance in $[h/300,200 C_0h]$ from one another. For a component
of large diameter in its sites, we can start at a nearby site
and follow a chain with steps of length at most $4C_0h$ until
first reaching distance $h/300$ from the start. For a small
component one of the other two conditions fails directly.

Departures account for $O_{C_0}(g)$ squares. To count the squares
associated with pairs, we form nested nets of all site locations.
Starting fine enough to keep all distinct locations, at each
doubling of scale $t$ we take a maximal $t$-separated subset of
the preceding net. Every site has a representative within $2t$.
The two sites of a pair have distinct representatives at $h/2^{14}$,
and at least one of these representatives drops out by the first
dyadic scale above $1000 C_0h$. We charge the square to that
location. The location drops out only once, with boundedly many
possible values of $h$ and boundedly many nearby squares for each
such value. This proves the linear bound for nonsimple layers.

There are also only linearly many maximal strings of simple
components. A string starts either at the top or at a child of
a nonsimple component. In the latter case it has a neighboring
square of its parent's layer on its boundary.

\paragraph{Replacing a string by a ring.}
Let $h'$ be the last child scale of the string. We choose $o$
within $h'/100$ of a persisting site and off the demands, using
the old center if its site persists here. We reserve a constant
$J$ of layers at each end, with boundedly many further exclusions
and buffers as described in \secref{walls}. Short runs remain
ordinary. For a long remaining run of layer scales
$h_{\rm out},\ldots,h_{\rm in}$, we use a ring about $o$.
The two squares may have any common orientation, with half-sides
chosen independently within $5\%$ of $C_0 h_{\rm out}$ and
$C_0 h_{\rm in}/2$, respectively.

A simple layer and its expanded squares lie at distances between
$C_0h/3$ and $2C_0h$ from $o$, by the definition of $N_h$.
We retain the first and last six layers of the run as ordinary
squares as well. Everything omitted lies inside the ring, which
itself lies within the same string from $4h_{\rm out}$ through
$h_{\rm in}/4$. Twenty buffer layers suffice to make the rings
disjoint. Only boundedly many squares meet each interface.

If the whole string starts at scale $h_*$, then
$S\le 2C_0h_*2^{-J}$ and $a\ge C_0h'2^J/2$. The persisting sites
are within $O(h')$ of $o$ and have size at most $h'$. All other
sites of size at most $h_*$ are farther than $100C_0h_*$ from
them. Taking $2^J\gg C_0 B_0\Lambda^3/\omega$ gives the ring
bounds, with fixed slack also on the indicated buffers. The same
separations applied to the parent center site give the last
assertion of the lemma. Below the negligible size of this site,
the charts are already sufficiently small relative to the distance
of any demand from it. The upper cutoff on $h$ bounds the outer scale.

\paragraph{The final subdivision.}
We assign priority first to rings and then to the expanded squares
in any order. In each square we form the arrangement of the lines
of its sides, of earlier neighboring sides and of incident ring
interfaces. The unassigned open faces give boundedly many ordinary
polygons per square. All boundaries can avoid the finite demands.
We specify the remaining choices of expansions and rings in
\secref{walls}.
\end{proof}

\paragraph{Guard radii and surviving items.}
A guard whose concentric double meets a chart has radius at least
$A s_*$, with $A$ as large an absolute constant as needed. Its site
gives this bound, since a central site in a ring would be too small
and too close to the center for the double to reach the ring.
Earlier guards require no new sites. The outer scale cannot increase,
and a group whose doubled guard missed the parent is irrelevant
there. On a ring and its buffers we use just the large exterior
guards. These estimates hold with fixed slack in the working
neighborhoods, with central guards excluded from calculations over
the hole.

If a free disk has a surviving demand $p$, every item of radius
$t<c u(p)$ is still available for an absolute $c>0$. Otherwise its
removal would have created a site within $2t$ of $p$ of size at
most $t/B_0$. The ordinary clearance or the ring alternatives exclude
such a site at the epoch of removal. Since local scale cannot
increase, this proves the assertion at all subsequent epochs.

\subsection{The price of a cut}

We can now explain the square-root weights of the concentric items.
For a disk far from the pivot of a cut, the probability of a hit
decreases with the distance. An item of the disk at roughly this
distance accounts for the expected cost at all smaller scales.

\begin{lemma}[Price of a short cut]\label{lem:short}
The length scale is $\ell=s$ in an ordinary square. In a ring
we work in a shell $c_1\ell\le |y-o|\le C_1\ell$, for fixed
positive constants. Consider a segment within $O(\ell)$ of a pivot
on a line through the pivot with bounded angular density, or a
segment in such a ball on a parallel translate of a fixed line with
offset density $O(1/\ell)$. Among free disks needed in the chart,
the following have total expected accounting weight $O(d)$.
\begin{enumerate}
\item Actual disks hit, even after a fixed concentric enlargement for
radii below $c_2\ell$, and remaining items hit at their own radii.
\item Disks of radius at least $c_2\ell$ meeting a ball of radius
$C_2\ell$ at any specified location, including the ring center.
\end{enumerate}
Here $c_2,C_2$ are any fixed positive constants. The same estimates
hold on the buffered versions of the charts. The pivot or reference
ball is fixed before sampling the direction or offset, possibly by
conditioning on earlier choices.
\end{lemma}

\begin{proof}
Items of radius at least $b\ell$ meeting a fixed ball of radius
$O(\ell)$ have total weight $O_b(d)$. Each contains a disk of
radius $b\ell/4$ in a fixed enlargement of the ball. A grid stabs
all these disks and the remaining item depth is at most $d$.
This also handles enlargements of actual disks of radius comparable
to $\ell$.

For a sufficiently small item that can be hit, a demand $p$ of
its disk has $u(p)\ge c_0\ell$ for a constant $c_0>0$. In a ring
the distance of $p$ from the shell is at most a fixed multiple of
the item radius. Consequently, for each such disk of radius $r$
all items up to $a_0\ell$ are available for a fixed $a_0>0$.
We may reduce $a_0$ as needed and use the grid bound for sizes
at least $a_0\ell/2$.

If the center of the disk is at distance $b=O(\ell)$ from the
pivot or reference center, the hit probability at size $t$ is
$O(\min(1,t/b))$, by the angle subtended or the offset bound.
At $b=0$ we use the bound one.
The two geometric series for $t$ below and above $b$ give total
expected weight $O(v_D\sqrt{r/\max(r,b)})$. We charge this to the
first item of radius at least $\max(r,b)$, capped at the last
radius at most $a_0\ell$. Its weight suffices up to a constant.
It contains the pivot or has radius at least $a_0\ell/2$ close
to the pivot. The depth bound at the pivot and the grid bound
therefore suffice.
\end{proof}

\subsection{The number of inherited boundaries}

A region may have acquired many tests by the time we refine it.
We use sites once more to bound the number of these tests needed
in a single new chart. Suppose the incoming region is an intersection
of tests with $k$ exposed straight or circular boundary pieces.
Each test locally keeps one side of a graph of bounded slope in
suitable coordinates. On each piece we assume that this holds in
a ball of radius $b$ at each of its points, with length $O(b)$,
or with $b=\infty$ for global graphs. For a disk we take $b=r_D/10$
and divide its boundary into a constant number of arcs. The
polygonal tests below have this property as well.

We place negligible sites at exposed endpoints. When $b$ is finite
we also place a bounded number of sites of size $b/B_0$ along the
piece so that each point is within distance $b$ of one. With these
$O(k)$ sites, only $O(1)$ pieces are needed in any chart containing
a demand. To see this, first observe that the mesh excludes endpoints
within $100s_*$ except inside the tiny central ball of a ring.
Each piece meeting the chart has $b\gg s_*$, since sites near the
center would force the entire piece too close to that center.
It extends at least $s_*$ in one direction in a ball of radius
$20s_*$. For a ring, a segment or short circular arc between two
central endpoints cannot reach the chart, and a long arc of such
a large circle must leave the ball.

We group these extensions by their directed graph axes in small
fixed angle bins, keeping the region above the graph in each frame.
After coalescing coincident pieces, the projections in one bin have
disjoint interiors. In a common column both exposed points would
have to satisfy both closed tests, forcing equal heights. Each
projection has length $\Omega(s_*)$, so their number is bounded.
We can enlarge the numerical ball factors for any fixed slope.
Membership is constant on the faces of the resulting arrangement.

We apply this rule separately to the old region and to the exterior
of a batch of newly purchased disks. The latter requires only
linearly many sites. The power functions $r_D^2-|p-c_D|^2$ have
affine differences and convex maximizing cells. At an exposed
crossing the two cells are adjacent, and each adjacent pair
accounts for at most two crossings. The adjacency graph is planar.
Here and below we can choose the initial radius increases generically
to avoid tangencies and triple circle intersections as well as ties
at demands.

\section{From attached disks to ordered contacts}\label{sec:walls}

New disks can attach in every epoch. To insert their entries in
the lists we must preserve the relative order of the old entries
that survive. We do this in two steps. First we associate a fixed
point of the plane with each entry. Then we divide a chart into
parts in which a projection gives the order of these points.

\subsection{Boundary graphs and leaders}

Consider a working neighborhood of diameter $O(s_*)$ containing
a demand. We use the guards whose doubles meet the neighborhood,
omitting central guards in a ring. Among old guards we need only
those with attachments relevant in the incoming parent. We group
the guards into bins of angular widths between $\gamma/2$ and
$\gamma$ according to their outward normals at the reference
center. Each attachment belongs to its guard's bin. We need only
neighborhoods containing a point outside the guards.

For bin $j$ we take the middle direction $v_j$ as up and $u_j$
perpendicular to it. In this frame any subfamily of the bin
together with its guards covers exactly the part of the neighborhood
below a $4\gamma$-Lipschitz upper graph. We write $F_j$ for the
graph of the whole bin. To see the slope bound, each large guard
has an upper arc throughout the projection interval, of slope at
most $2\gamma$, with the neighborhood above its center. At any
point of an attachment strictly above this arc, the horizontal
coordinate relative to the guard center and \eqn{normal} put the
disk normal within $3\gamma$ of $v_j$. The attachment can therefore
protrude only by an upper arc with the stated slope bound. Taking
maxima preserves the bound. We allow a fixed margin on the
projection interval and extend the graphs constantly beyond it.
On ring buffers we use the same exterior families over the whole band.

A \emph{leader} at a column is a disk attaining the maximum there.
Its graph together with its guard has the same slope bound and
touches $F_j$ at that column. We call this the purchased graph
when we buy the leader. An extended value uses the leader at the
endpoint. If we buy a leader at the column of $o$, writing $\Delta_j$
for the height of $F_j$ above $o$ there, every remaining demand $p$
satisfies
\begin{equation}\label{eq:cone}
 (p-o)\cdot v_j > \Delta_j-4\gamma |(p-o)\cdot u_j| .
\end{equation}
For a demand in the bin union, the reverse weak inequality holds
with $+4\gamma$. Its depth $f_D(p)$ in any covering member is at
most $8\gamma |(p-o)\cdot u_j|$. The same statements hold with
another small bin width in place of $\gamma$.

Two bin axes at distance at least $30\gamma$ modulo $\pi$ give
a unique intersection of the extended graphs. Solving for the two
normal coordinates is a contraction, since the inverse linear map
has norm at most $2/\sin(30\gamma)$ from the maximum norm.
If we buy both leaders at the intersection, the two cones of
slope $4\gamma$ about the respective tangents meet only at the
purchased apex. Thus no demand remains in both bins. The use of
extended graphs makes the argument valid even for an intersection
outside the chart.

\subsection{Fixed markers on Voronoi stars}

Each original point has an \emph{owner}, the disk maximizing $f_D$
over the fixed witness. We use the additively weighted Voronoi
diagram as in Gibson and Pirwani~\cite{GP}. The segments from
$c_D$ to points owned by $D$ form a \emph{star}. At every point
of the star, $D$ is the strict maximizer and the point lies inside
$D$. Moving toward $c_D$ increases $f_D$ by the distance moved and
every other depth by at most that much. It follows that different
stars are disjoint.

A disk that serves a demand $p$ need not own it. We represent its
entry for $p$ by a point $z$ that it does own
(Figure~\ref{fig:marker}). At the first attachment covering $p$
in its lineage we fix $v_p$ equal to the normal of any such disk
there. When $D$ attaches, it can compete at $p\in D$ on sign
$v\in\{v_p,-v_p\}$ with a point $z$ originally owned by $D$ if
\[
     |n_D(p)-v|\le K/20,\qquad (z-p)\cdot v\ge K|z-p|.
\]
On each sign we keep the candidate maximizing $z\cdot v$, breaking
ties permanently. We call $z$ its \emph{marker} and $D$ its
\emph{label}. The comparison includes demands whose owners are
still free. An old entry either stays unchanged or disappears.
A payment for a winner removes its winning demands in that part,
and a losing candidate can never return.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\sffamily\footnotesize,
 head/.style={anchor=west,font=\sffamily\small\bfseries,text=slate},
 line/.style={draw=slate!55,line width=.6pt},
 spoke/.style={draw=ink,line width=.95pt,line cap=round}]
\begin{scope}[xshift=3.25cm]
\node[head] at (-3.30,4.19) {Attachment to a guard};
\begin{scope}
\clip (-3.17,.04) rectangle (3.17,3.71);
\path[fill=ink!10] (0,1.62) circle(1.81);
\fill[teal!10] (0,-4.49) circle(7.23);
\draw[teal,thick] (0,-4.49) circle(7.23);
\draw[ink,thick] (0,1.62) circle(1.81);
\draw[line,densely dashed] (0,-4.49) circle(7.92);
\end{scope}
\node[text=teal] at (-2.55,1.79) {$G$};
\node[text=ink] at (1.27,.99) {$D$};
\coordinate (cp) at (0,1.62);
\coordinate (dp) at (-.35,2.96);
\coordinate (sp) at (.44,3.27);
\draw[spoke] (dp)--(cp)--(sp);
\draw[amber,dashed,thick] (dp)--(sp);
\fill[ink] (cp) circle (1.5pt) node[below] {$c_D$};
\draw[slate,thin] (dp)--(-1.5,3.48) node[left=0pt] {$p$};
\draw[amber,thin] (sp)--(1.41,3.54) node[right=0pt] {$z$};
\fill[slate] (dp) circle(1.8pt);
\fill[amber] (sp) circle(1.8pt);
\draw[slate,thin,<->] ($(0,-4.49)+(72:7.23)$)--($(0,-4.49)+(72:7.92)$);
\node[text=slate,anchor=west] at (2.35,2.72) {$\lambda r_D$};
\end{scope}
\draw[slate!25] (7.13,.1)--(7.13,4.33);
\begin{scope}[xshift=7.70cm]
\node[head] at (-.1,4.19) {Buying the leader at a column};
\fill[ink!9] (1.12,2.26)--(5.49,3.35)--(5.49,1.17)--cycle;
\draw[line,dashed] (1.12,.61)--(1.12,3.48);
\draw[teal,line width=.9pt] (.04,2.45) -- (1.12,2.26)
  .. controls (2.32,2.048) and (4.43,1.63) .. (5.49,1.39);
\draw[ink,line width=.9pt] (.04,2.45) -- (1.12,2.26)
  .. controls (2.12,2.49) and (4.39,2.96) .. (5.49,3.17);
\draw[ink!65,densely dashed] (1.12,2.26)--(5.49,3.35)
   (1.12,2.26)--(5.49,1.17);
\fill[ink] (1.12,2.26) circle (1.85pt);
\node[text=slate] at (1.12,.34) {$X$};
\node[anchor=west,text=ink] at (5.49,3.17) {$F_j$};
\node[anchor=west,text=teal] at (5.49,1.39) {leader};
\draw[line,densely dotted] (4.13,.65)--(4.13,2.88);
\node[text=slate] at (4.13,.34) {$x_p$};
\draw[thick,dashed,amber] (4.13,1.94)--(4.34,2.67);
\fill[slate] (4.13,1.94) circle(1.8pt) node[left] {$p$};
\fill[amber] (4.34,2.67) circle(1.8pt) node[left] {$z$};
\draw[slate,thin,<->] (1.12,.81)--(4.13,.81);
\node[text=slate,anchor=south] at (2.64,.82) {$|x_p-X|$};
\end{scope}
\end{tikzpicture}
\caption{Choosing a marker and bounding its displacement, with the
thickness and slopes exaggerated. On the left, $p$ and $z$ are
both originally owned by $D$. Its star lets $D$ use $z$ to
represent $p$. The dashed arc bounds how far $D$ can extend
beyond $G$. On the right the full graph and the purchased graph
agree at $X$. Their slopes bound the height available to a
surviving demand, which also bounds its distance to its marker.}
\label{fig:marker}
\end{figure}

\begin{lemma}\label{lem:history}
With $O(1)$ purchases of new light disks per chart, every winning
normal at a surviving demand differs from its sign by at most $\xi$.
Once the owner attaches, the demand has a winner.
\end{lemma}

\begin{proof}
For this comparison we include all earlier attachments in the
lineage, even those no longer winning. Among new bins we make the
pairwise purchases above. At an intersection $o$ of a new bin $j$
and an old bin $k$ at angular distance at least $\xi/2$ modulo
$\pi$, we buy just the new leader.

Suppose a remaining demand $p$ in both bins has a new disk $D$
with an owned point $z$ satisfying
$(z-p)\cdot n_D(p)\ge(K/2)|z-p|$. This includes every new
candidate and the owner with $z=p$. Projection on $n_D(p)$ gives,
for $t=|p-o|>0$,
\[
  f_D(z)+(K/2)|z-p|\le f_D(p)\le8\gamma t .
\]
By \eqn{cone}, $|(p-o)\cdot v_j|\le4\gamma t$. Consequently
$|(p-o)\cdot v_k|\ge\xi t/5$, with negative sign by coverage.
The old graph is above $p$ by at least $\xi t/6$. Its leader $E$
at this column covers $p$ since $p$ avoids guards. Projecting the
vertical rise onto $n_E(p)$ gives $f_E(p)\ge\xi t/12$. Hence
\[
             f_E(z)\ge\xi t/12-16\gamma t/K>8\gamma t,
\]
contradicting ownership of $z$ by $D$. Thus the new normal agrees
modulo $\pi$ to within $\xi$ with all earlier covering normals,
including the first. The choice of sign fixes the orientation.
In particular the owner qualifies with $z=p$ when it attaches.
Applying this argument at each birth proves the lemma.
\end{proof}

For the remaining geometry the \emph{live} family consists of the
old light labels with a winner in this parent after heavy and forced
payments, and all new light attachments. Its bin axes and extended
graphs stay fixed in the chart, even after purchases or a change of
reference point. A surviving demand covered by this family is a
\emph{contact}. We buy the center leaders and all pairwise
intersection leaders as above. For a winning entry of bin $j$,
a leader purchase at the column of $o$ gives, by the same depth
comparison,
\begin{equation}\label{eq:shift}
  |z-p|\le (20\gamma/K)|(p-o)\cdot u_j|.
\end{equation}

If we tilt the frame by at most $1/20$, the graph is still an
upper graph and taking maxima commutes with the change of coordinates.
For a purchase at tilted abscissa $X$, we take $o$ at the graph
point there. By \eqn{cone} the new horizontal displacement is at
least $0.9$ times the old one. Thus $|z-p|\le(30\gamma/K)|x_p-X|$.
At every indicated column we buy the individual fine-bin leaders.
The center purchases put markers in the working enlargement and,
in a ring of center $o$, within $(20\gamma/K)|p-o|$ of their demands.

\subsection{Chambers and their walls}\label{sec:wall}

The drawing in \secref{drawing} uses convex chambers. In each
chamber all bins covering contacts will have axes within $2\rho$
of a common axis modulo $\pi$. We use the two signs of the common
axis as up and down, perturbing it slightly to avoid vertical walls.
We need the following two properties.
\begin{enumerate}
\item[(i)] Every segment $[p,z]$ stays strictly on the chamber side
of every wall.
\item[(ii)] For an upward bin within $10^4\rho$ of up, its graph
lies strictly below any upper wall between any two marker abscissas
in the chamber, including the endpoints. The markers may have
either sign. For downward bins the reflected condition holds.
\end{enumerate}

\paragraph{A sufficient condition for one wall.}
We buy the leaders in every bin at a reference point $o$ and write
$R_p=b+|p-o|$, where $b\ge0$ will depend on the wall. Let
$\eta=10^3\gamma/K$. For a wall line $\ell$ making angle greater
than $\eta$ with the bin tangent, we buy the leader at the unique
crossing of $\ell$ with the graph. For (ii), once the chamber
directions are known, we also buy every possible covering bin's
leader at that abscissa in chamber coordinates. For each remaining
bin, called tangent to $\ell$, we require that every contact satisfy
\begin{equation}\label{eq:clear}
 \dist(p,\ell)\le10^4\eta R_p \quad\Longrightarrow\quad
    \dist(o+\Delta_jv_j,\ell)>10^7\eta R_p .
\end{equation}

For a transverse crossing, a contact of the bin lies in the tangent
cone at the crossing. By \eqn{shift} its marker stays on the same
side of the line. The full and purchased graphs cross the line in
the same sense at the same abscissa. Since the demand avoids the
purchase, the full graph lies below an upper wall at a demand below
that wall. The extra column purchases keep the marker abscissas on
the corresponding side of the crossing. This proves (i) and (ii)
in the transverse case.

For a tangent bin let $e=o+\Delta_jv_j$. A contact of the bin has
$|p-e|\le3R_p$ and normal coordinate within $4\gamma R_p$ of that
of $e$, so \eqn{clear} gives (i). For (ii) let $p$ be the endpoint
demand with larger $R_p=R$. In chamber coordinates let $h$ denote
signed vertical height above the line. The slopes of both the graph
and the purchase differ from the wall slope by at most $4\eta$.
From $x_p$ through the marker interval their heights above the wall
differ from $h(e)$ by at most $4\eta(3R+|\Delta_j|)$. At $x_p$ the
purchased graph is below $p$, which is itself below the upper wall.
A failure of (ii) would therefore imply
\[
 |h(e)|+|h(p)|\le 20\eta(3R+|\Delta_j|).
\]
Since $|\Delta_j|\le2(|h(e)|+|h(p)|+R)$ by projection, this
contradicts \eqn{clear}. Reflection gives the downward case.

\paragraph{Subdividing an ordinary chart.}
We separate each pair of bin axes at distance at least $\rho$
modulo $\pi$. At the graph intersection $o$ of the pair we buy
all leaders. In suitable coordinates $(s,t)$ about $o$ the two
normals are $(\pm\sin\theta,\cos\theta)$, with
$\rho/2\le\theta\le\pi/2-\rho/2$. By \eqn{cone},
\[
  \cos\theta\, t\ge \sin\theta\,|s|-4\gamma|p-o| .
\]
Thus $t\ge(\rho/10)|p-o|$ for all surviving demands. The reverse
inequalities for contacts show that the two kinds of contacts have
opposite signs of $s$, with $|s|\ge(\rho/10)|p-o|$.

If both kinds occur, let $T$ be the smaller of their maximum
$t$ values. A T-shaped cut separates them. Its crossbar is
$t=\theta'T$, with $2<\theta'<3$, and its stem is $s=0$ below
the crossbar. Above the crossbar at most one kind occurs. The
margins just proved allow each line to rotate by $c\rho$ about its
indicated point on the $t$-axis for a sufficiently small absolute $c$.

We verify \eqn{clear} with $b=T$. Contacts near the crossbar in
that test lie within $50T/\rho$ of $o$. At a fixed rotation only
$O(1/K)$ bins are tangent. Excluding choices of $\theta'$ that
bring the crossbar within $10^9\eta T/\rho$ of their reference
points loses a vanishing fraction. For a bin tangent to the stem,
the normal lies within $c\rho+\eta$ of a signed $s$-axis. Of the
two kinds of contact immediately after the purchases at $o$, the
one with the opposite sign of $s$ has a contact with $t\ge T$.
Using it in \eqn{cone} forces $\Delta_j\le-(\rho/20)T$. The
reference point is at distance at least $\rho T/30$ from the
stem, while demands below the crossbar have $|p-o|\le50T/\rho$.
Thus $\eta\ll\rho^2$ suffices.

The opposite margins put the intersection within $O(1/\rho)$
chart diameters. Random rotations and a random $\theta'$ give
expected cost $O(d)$ on both supporting lines by \lemref{short},
conditioning on $\theta'$ for the crossbar. Averaging gives choices
with this cost and the required clearances. The overlay of the
T-shaped cuts, each stem used only in its half, gives a bounded
number of convex chambers with the required direction property.
Each is a \emph{panel} in which we will coordinate two ordered sides.

\subsection{Rings and mesh interfaces}\label{sec:ring}

A ring can span many scales. We first fix one exterior family for
the whole string, with bins at the chosen center $o$, before choosing
offsets or interfaces. In the reserved interior of a string starting
at $h_*$ we use guards of radius at least $B_0 h_*$ whose doubles
meet the working ball. By site separation, smaller new guards are
central or too far away. Relevant old guards are already large.

After buying all leaders at $o$, we exclude the layers $h$ for which
$\gamma C_0h/100\le|\Delta_j|\le1000 C_0h$ for some bin, along with
a fixed buffer on both sides. This excludes boundedly many layers.
Throughout a remaining ring and its immediate buffer each offset is
either small, $|\Delta_j|\le\gamma\min(a,|p-o|)$, or large,
$|\Delta_j|\ge100|p-o|$. A large positive offset leaves no demand
and a large negative offset gives no contact. Thus for
$u=(p-o)/|p-o|$,
\begin{equation}\label{eq:rays}
 u\cdot v_j\ge-5\gamma\quad\text{for all small offsets},\qquad
 |u\cdot v_j|\le5\gamma\quad\text{for a bin covering }p .
\end{equation}

The contact directions lie in at most two arcs of width $O(\gamma)$,
which we call \emph{rays}. To see this, one small-offset condition
already confines the feasible directions to an interval of length
$\pi+O(\gamma)$. Suppose three contact directions occurred in order
with both consecutive gaps above $100\gamma$. A nearly tight test
at the middle one is violated on one side until within $O(\gamma)$
of angular distance $\pi$, excluding the extreme on that side.
Moreover, on a short angular interval, nearly tight tests with the
same sign of angular derivative have contacts within $O(\gamma)$ of
one another. Each test holds weakly at the other's contact, and the
derivative has magnitude above $0.9$ between them.

This gives two types of panels (Figure~\ref{fig:chambers}).
\begin{itemize}
\item In \emph{type P}, two small-offset normals are within $\alpha$
of opposite. All demands lie within $3\alpha$ of the two directions
of the first tangent. We divide the ring by the perpendicular line
through $o$. Each half is a panel with one side per sign and one
narrow ray per occupied sign.
\item Otherwise, in \emph{type F}, the ring is one panel. Each ray
has just one sign and is one ordered side. Distinct rays have angular
separation at least $\alpha/2$ by the derivative observation.
\end{itemize}

We rotate the squares so that their side directions and corner rays
avoid all possible contact directions from \eqn{rays} and their
negatives by a fixed angular margin. This is possible by excluding
short intervals and taking $K$ small compared with the margin.
Joining corresponding corners gives four convex quadrilaterals.
Within one quadrilateral we separate rays by an intermediate radial
wall if they are farther apart than $\rho/2$, and use one chamber
otherwise. These walls serve only for the drawing.

The angular clearance gives the wall test with $b=0$, since contacts
are at distance $\Omega(\rho)|p-o|$ from a separating wall. For an
interface edge we take $b$ equal to its half-side. A contact near the
line in \eqn{clear} has distance from $o$ comparable to $b$ by angular
avoidance. The two offset alternatives put the reference point of
any tangent bin close to $o$ or far from the line. In the ordinary
squares meeting an interface we use the same exterior graphs and
purchases at $o$. There the interface is transverse to every contact
tangent.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize,>=Latex,
 wall/.style={draw=slate!80,line width=.65pt},
 cut/.style={draw=amber,line width=1.1pt},
 ray/.style={ink,line width=1.25pt,line cap=round},
 rayb/.style={teal,line width=1.25pt,line cap=round},
 head/.style={anchor=west,font=\sffamily\small\bfseries,text=slate}]
\begin{scope}
\node[head] at (-2.34,4.36) {Triangle};
\path[fill=ink!6] (0,0)--(-2.13,3.68)--(2.13,3.68)--cycle;
\path[fill=amber!12] (0,0)--(-1.24,2.15)--(1.24,2.15)--cycle;
\draw[wall] (0,0)--(-2.13,3.68)--(2.13,3.68)--cycle;
\draw[cut] (-1.245,2.15)--(1.245,2.15);
\draw[cut] (0,0)--(0,2.15);
\draw[ray] (0,0)--(-.405,.9);
\draw[ray,dashed,thin] (-.405,.9)--(-1.5,3.33);
\draw[rayb] (0,0)--(1.49,3.31);
\foreach \y in {.44,.67,.9} {\fill[ink] (-.45*\y,\y) circle(1.65pt);}
\foreach \y in {.58,1.25,1.54,2.70,3.20} {\fill[teal] (.45*\y,\y) circle(1.65pt);}
\fill[slate] (0,0) circle (1.5pt) node[below] {$o$};
\draw[slate!85,thin] (-1.37,.9)--(-.5,.9);
\node[text=ink,anchor=east] at (-1.35,.9) {$T$};
\node[anchor=south,text=amber] at (0,2.18) {$\theta'T$};
\node[anchor=east,text=ink] at (-.56,1.36) {$j$};
\node[anchor=west,text=teal] at (1.18,2.62) {$k$};
\end{scope}
\begin{scope}[xshift=5.14cm,yshift=1.83cm]
\node[head] at (-2.01,2.53) {Ring of type P};
\path[fill=slate!5] (-1.84,-1.84) rectangle (1.84,1.84);
\begin{scope}
\clip (-1.84,-1.84) rectangle (1.84,1.84);
\begin{scope}[rotate=17]
\fill[ink!9] (0,-3) rectangle (3,3);
\fill[teal!8] (0,-3) rectangle (-3,3);
\draw[cut] (0,-3)--(0,3);
\foreach \s in {-1,1}{
  \draw[ray] (\s*.3,.046)--(\s*1.97,.046);
  \draw[rayb] (\s*.3,-.046)--(\s*1.97,-.046);
  \foreach \t in {.58,.91,1.35,1.72} {
     \fill[ink] (\s*\t,.046) circle(1.65pt);
  }
  \foreach \t in {.77,1.2,1.53} {
     \fill[teal] (\s*\t,-.046) circle(1.65pt);
  }
}
\end{scope}
\end{scope}
\draw[wall] (-1.84,-1.84) rectangle (1.84,1.84);
\draw[wall,fill=white] (-.28,-.28) rectangle (.28,.28);
\node[text=slate] at (0,0) {$o$};
\node[text=teal] at (-.95,.96) {half};
\node[text=ink] at (.99,-1.01) {half};
\end{scope}
\begin{scope}[xshift=10.21cm,yshift=1.83cm]
\node[head] at (-2.01,2.53) {Ring of type F};
\draw[wall,fill=slate!5] (-1.84,-1.84) rectangle (1.84,1.84);
\begin{scope}
\clip (-1.84,-1.84) rectangle (1.84,1.84);
\path[fill=ink!9] (0,0)--(18:4) arc[start angle=18,end angle=117,radius=4cm]--cycle;
\draw[ray] (18:.25)--(18:2.7);
\draw[rayb] (117:.25)--(117:2.7);
\foreach \t in {.49,.86,1.02,1.47,1.72} {\fill[ink] (18:\t) circle(1.65pt);}
\foreach \t in {.55,.94,1.33,1.58,1.86} {\fill[teal] (117:\t) circle(1.65pt);}
\foreach \t in {45,135,225,315} {\draw[slate!55,densely dashed] (\t:.38)--(\t:2.75);}
\end{scope}
\draw[wall,fill=white] (-.28,-.28) rectangle (.28,.28);
\node[text=slate] at (0,0) {$o$};
\node[fill=slate!5,text=slate,inner sep=1pt] at (0,-1.11) {one panel};
\end{scope}
\end{tikzpicture}
\caption{Basic partitions, with angular separations exaggerated.
The T cut separates contacts of two bins in a triangle.
In type P the near-opposite normals confine \emph{all} demands
to two narrow sectors. The central cut gives two panels, each
with two possible signs. In type F only the contacts are
confined to the two rays. The dashed corner lines on the right
are walls for the drawing. The entire ring stays together
at this step.}
\label{fig:chambers}
\end{figure}

\paragraph{Choosing the mesh edges.}
We can now fix the remaining choices of \lemref{mesh}. We sample
the ring half-sides uniformly in the stated ranges. We take the
union of candidate disks over all admissible positions of each
interface. One possible position suffices to give the item
availability used in \lemref{short}, since the remaining items
and their depth bound are fixed before sampling. For each
supporting line we count the cost in its interface shell and
separately in all potential neighboring ordinary squares, at their
own scales. There are boundedly many such squares and the offset
densities are admissible, so \lemref{short} gives choices of
cost $O(d)$.

For each ordinary square we fix the bin systems on its full possible
enlargement, using its center for $o$ and $b=s$. We move each of
its four edges independently outward by between $1/100$ and $1/50$
of the side length. We test the full line in this square and each
possible neighbor, excluding offsets within $10^9\eta s$ of the
reference points of tangent bins. Only $O(1/K)$ bins per square
matter, excluding a fraction $O(\gamma/K^2)$.

We also use bins of width $K$ with center purchases. When an edge
is within $100K$ of such a tangent, we exclude distances below
$10^5Ks$ from its reference point. This costs a fraction $O(K)$
and by \eqn{cone} and \eqn{shift} gives marker clearance $1000Ks$
for contacts of the bin. The neighbor bound is absolute. Hence
the remaining fraction is bounded below, so \lemref{short} gives
an admissible choice costing $O(d)$ per edge. No choice of one
edge depends on another. The estimates apply to every ordinary
face cut out by these lines.

\paragraph{The central division in type P.}
This cut can be arbitrarily long relative to the inner scale, so
\lemref{short} alone does not bound its cost. We show that after
two extra leader purchases the free disks meeting demands in both
halves have total accounting weight $O(d)$.

For $\pi_A(p)=r_A^2-|p-c_A|^2$, the difference $\pi_A-\pi_J$ is
affine. If two points in $A$ outside $J$ have a chord meeting the
vertical axis at $(0,z)$, this difference is positive there.
It follows that
\begin{equation}\label{eq:push}
 (0,h)\in J,\quad (h-z)(y_{c_A}-y_{c_J})\ge0
                    \quad\Longrightarrow\quad (0,h)\in A .
\end{equation}

We center coordinates at $o$ with the first tangent horizontal.
In this paragraph we adjust $a,S$ by fixed factors so that
$a\le |x|\le S$ and $|y|\le|x|/10$ on demands. We buy the downward
bin leader $U$ at $x=0$ and its upward counterpart. The lower
boundary point $(0,u)$ of $U$ has $|u|\le a/10$ by the offset
and slope bounds. Its guard $H$ (possibly $U$ itself) has lower
height $h$ there with $|h|\le a+2\lambda r_U$, since the normal
is nearly down and $U$ protrudes at most $\lambda r_U$ beyond $H$.

A disk $A$ joining the two halves has radius $r\ge a$. The grid
bound covers disks with $r\ge S$ or meeting the central segment
$|y|\le2a$ on the axis. In the other cases we may assume by
reflection that the chord intercept has $z>2a$. Both abscissas
have magnitude at most $2r$, so $y_{c_A}\le1.2r$. If $r\le r_U/8$,
then $y_{c_U}\ge u+0.9r_U>y_{c_A}$, and \eqn{push} puts $(0,u)$
in $A$, a contradiction. Otherwise $y_{c_H}>y_{c_A}$. For
$z\ge h$ we apply \eqn{push} with $H$, and for $z<h$ we use the
intercept itself. In either case $A$ meets the segment
$|y|\le a+2\lambda r_U$ and $r\ge\max(a,r_U/8)$, so the grid
bound applies again.

\section{A planar drawing of the orders}\label{sec:drawing}

Inside each chamber we draw a curve, called a \emph{rail}, along
each list and join the markers to it from one side. The drawing
will give us a plane graph whose rotations specify the orders of
the markers. It is used only in the proof.

We draw the stars of live labels in this parent. Each star includes
the segments to its current winning markers and to \emph{all earlier
winning markers of the same attachment}, even those in other parts
or since deleted. These are subsets of the disjoint original stars.
Keeping the earlier segments will allow us to use the drawing to
control later insertions in \secref{past}.

\subsection{Slope bounds for stars and markers}

In chamber coordinates, the \emph{upper bins} are those within
$10^4\rho$ of the upward direction. The lower bins are defined by
reflection. We first show that a downward cone from an upper star
is disjoint from all lower stars in the chamber.

\begin{lemma}\label{lem:star}
Let $q$ be on an upper star in the closed chamber. The segment
containing it points within $K/10$ of up. If a point $p$ there
satisfies $y_q-y_p\ge(K/2)|x_q-x_p|$, it belongs to that disk or
its guard. No such $p$ is on a lower star.
\end{lemma}

\begin{proof}
Suppose $q\in[c_D,z]$, with guard $G$. Write $r=r_D$, $R=r_G$,
$\tau=K/200$ and $\ell$ for the chart diameter. By our choices of
constants, $\ell\le\tau^4 R$ and $\lambda\le\tau^4$. At the demand
producing $z$, the displacement to $z$ had positive projection on
the guard normal or was zero. Hence $z$ is outside $G$, and
\[
 0<f_D(z)\le\lambda r,\qquad f_D(q)\le \ell+\lambda r .
\]
The second bound follows by comparing with a demand in the chart
outside the guard. Thus $|q-z|\le2\tau^4R$ and $|q-c_G|\ge R-\ell$.
The guard normal at $q$ is within $10^4\rho+O(\gamma)$ of up, and
at $z$ it changes by $O(\tau^4)$. By \eqn{normal} the segment
points within $\tau$ of up.

For $w=(x,y)$ with $y>0$, $y\ge (K/2)|x|$ and $y\le K^2R/1000$,
we claim that
\[
       \max(f_D(z-w),f_G(z-w))\ge f_D(z)+y/3 .
\]
For $J=D,G$ with $y\le K^2r_J/1000$, we have
$|z-c_J|\ge r_J/2$, $n_J(z)\cdot w\ge0.8y$ and $|w|^2\le5y^2/K^2$.
Squaring gives $|z-w-c_J|\le |z-c_J|-y/2$. When the condition on
$y$ holds for $D$ this proves the claim directly. Otherwise it holds
for $G$, and $f_G(z)\ge f_D(z)-\lambda r\ge f_D(z)-y/6$.

For $p$ as in the statement, $z-p$ remains in the cone and has
length at most $2\ell+\lambda r$. This proves coverage, including
the immediate case $z=p$. Suppose now that $p$ lies on a lower
star with endpoint $z'$ and label $E$. Then $z-z'$ also lies in
this cone and is nonzero by disjointness. By a half turn and an
exchange of the two stars if necessary, we may take $R$ to be
the larger guard radius. We have $|z-z'|\le3\ell+2\lambda R$.
The claim and strict ownership imply $f_E(z')>f_D(z)+y/3$ where
$y=y_z-y_{z'}$. But $f_E(z')\le\lambda r_E$, so $y<3\lambda r_E$.
The same estimate from $z'$ using $E$ alone contradicts ownership
at $z$.
\end{proof}

The second slope bound concerns an upward marker $z_i=(x_i,y_i)$
of demand $p_i$. For every upper star point $q$ in the closed chamber,
\begin{equation}\label{eq:trace}
                         y_q-y_i\le2K|x_q-x_i|.
\end{equation}
Otherwise $q-z_i$ belongs strictly to the candidate cone at $p_i$,
since the signed direction there is within $K/200$ of up. Adding
$z_i-p_i$ preserves that cone. By \lemref{star} the disk of $q$
covers $p_i$, which avoids the guard. Its normal there passes the
angular test. Continuing from $q$ to the endpoint of its segment
adds another vector in the cone. This originally owned endpoint
qualified when the disk attached and beats $z_i$, a contradiction.
In particular the markers themselves lie on a $2K$-Lipschitz
graph. We coalesce coincident markers, which necessarily have
the same label.

\subsection{Constructing the rails}

The covering graphs of opposite signs can overlap. A curve following
the top of the upper family might therefore cross a lower star.
Instead we use \eqn{trace} to construct a rail close to the upper
stars, after restricting the space available to it by affine bounds.
We describe the upward construction on the whole interval $I$ of
its marker columns. An empty sign needs no rail. Bins outside the
upper and lower families are called \emph{far}.

\paragraph{Affine bounds from each far bin.}
Let $F$ be the maximum graph of bins within $2\rho$ of up. Its
slope has magnitude at most $3\rho$. For each far bin we buy
its leader and a leader of $F$ at their unique crossing, as well
as the individual leaders within $2\rho$ of either sign at this
column. Uniqueness follows from the contraction in \secref{walls}.
We do the same for the downward direction and take the marker
intervals after these purchases.

We translate the crossing to zero and orient $x$ so that the far
normal has horizontal component at least $5000\rho$. Throughout
$|y|\le20\rho |x|$, for $x\ne0$, the sign of $x$ determines the
side of both the far graph and its purchase, by their native slopes.
Positive $x$ is exterior. A surviving upward demand $p$ satisfies
$|y_p|\le3\rho|x_p|$ by $F$ and its purchase. It misses the far
purchase, so $x_p>0$. By \eqn{shift} at the tilted column,
$|z-p|\le\rho x_p$. Thus $x_z>0$ and $|y_z|\le5\rho x_z$.

We claim that over $I$ every upper star in the chamber lies below
$20\rho x$ and every lower star above $-20\rho x$. First consider
a marker column $x_z$. For bins within $2\rho$ of up we have the
bound from $F$. For bins within $2\rho$ of down, avoidance at $p$
of their purchases through column zero puts their lower graphs
above $y_p-6\rho x_p$ at $x_p$. Other upper or lower bins cannot
cover $p$ by the chamber directions. Transferring to $x_z$ with
slopes at most $2\cdot10^4\rho$ gives the respective one-sided
bounds $\pm10\rho x_z$. Each individual graph is affine plus a
$10\gamma$-Lipschitz function, by rotating chords of native slope
at most $4\gamma$. Its deviation at $x$ from its chord on $I=[l,r]$
is at most $20\gamma(x-l)\le20\gamma x$. This proves the claim
throughout the interval.

\paragraph{Separating the two rails.}
In the original coordinates let $h$ be the maximum of the lower
lines just obtained and the lower walls, and $H$ the minimum of
the upper lines and upper walls. By the wall test, all upper stars
in the closed chamber over $I$ are strictly below $H$ and all
lower stars above $h$. Upward markers lie strictly between the two,
so $h<H$ throughout by convexity. Far stars miss this strip.

For the compact set $U$ of upper star points in the closed chamber
over $I$ we define
\[
 g_+(x)=\max\left\{h(x),\ \max_{(s,t)\in U}\{t-2K|x-s|\}\right\}.
\]
By \eqn{trace} this function equals $y_i$ at each marker column
$x_i$. The cones from the two extreme markers make terms of $h$
of absolute slope greater than $2K$ redundant. Thus $g_+$ is
$2K$-Lipschitz and polygonal, since a segment contributes just its
endpoint cones and possibly its own line on its projection.
It lies strictly below every lower star at its column by \lemref{star}.
Also $g_+<H$. For each cone term the difference from $H$ is convex
on either side of $s$ and negative at $s$ and both endpoints.

On overlaps the reflected construction gives $g_+<g_-$. To see
this, compare any term of the maximum with any term of the minimum.
Their difference is convex between the source abscissas of the
cones and on either side. At each such abscissa the strict star
comparison just proved applies. At overlap endpoints one graph is
at a marker.

Our rails are the translates of $g_+$ up and $g_-$ down by a
sufficiently small $\delta_0$. All strict comparisons persist by
compactness. The vertical segments of length $\delta_0$ joining
the markers to their rails meet no other star or rail. We take
$\delta_0$ smaller than $K$ times every positive marker spacing,
disk radius, chart scale and inner half-side $a$ in use. Singleton
rails are allowed. Each rail has slope bounded by $2K$. In
particular a subarc and its two attachments have diameter at most
a constant times the spacing of the two distinct markers. Contracting
the rails and stars gives a plane incidence graph whose rotations
at the rails are the marker orders up to cyclic shift and reversal.

\section{Geometric cuts and inheritance of order}\label{sec:cuts}

The drawing gives an order on the markers. A subproblem, however,
must be specified by tests on the demands themselves. We show that
the two partitions agree after a bounded number of purchases and
that the surviving markers retain their order under refinement.

We read a side of a panel by increasing projection onto its tangent
direction. On ordinary panels and in type P the two sides use a
common projection. In type F the projections run along the rays
away from $o$. For now we allow any tilt within $1/50$ preserving
the order. By \eqn{trace} the order on a side is unchanged up to
reversal. In a ring the rail subarc between two markers on one ray
and their attachments stay within $O(K+\rho)$ of that ray in angle.
In the radial frame the first marker has $x_1>0$,
$|y_1|=O(\rho+\gamma/K)x_1$, and the subarc satisfies
$|y|\le |y_1|+O(K)(x-x_1)+\delta_0$.

\begin{lemma}[Physical cuts]\label{lem:cut}
A panel admits a cut at a prescribed gap on one side, at a common
coordinate on both sides, or with a constant fraction of a given
mass on either side. In the last case the mass is on finitely many
points with no individual mass above a sufficiently small fixed
fraction. Each cut uses boundedly many tests and purchases and costs
$O(d)$ on free items as in \lemref{short}. Each part takes an
interval of each list after deletions, and a surviving demand
follows all its markers.

For $k$ ordered common thresholds we can use nested cuts with
\emph{total} free cost $O(kd)$. Any consecutive group of resulting
intervals is described by its two extreme tests before purchases.
It suffices to make the purchases for an interval's two endpoints
inside that interval only.
\end{lemma}

\begin{proof}
For a gap in an ordinary panel, a nearly vertical line through
an interpolated point in the gap suffices. For a balanced cut
we use such a line through a weighted centerpoint. A centerpoint
exists by planar Helly applied to the convex hulls of sets of
mass greater than two thirds. Each closed half-plane through it has
at least a third of the mass. A random small tilt gives the cost
estimate, and a slight perturbation can lose just one mass position.
We buy leaders where the line crosses the covering bin graphs.
By \eqn{shift} and transversality, surviving demands follow their
markers, and by \eqn{trace} each list splits in order.

\paragraph{A common threshold on two sides.}
For a prescribed coordinate $X$ we need the cut to pass through
two specified points, one on each of two boundary graphs called
\emph{fronts}. For each occupied sign we take the bins within
$2\rho$ of the \emph{geometric} chamber sign before tilting to
the ordering frame. Their maximum upper or minimum lower graph in
that frame gives the corresponding front $H_1$ or $H_2$. We repeat
the occupied front if one sign is absent and use the constant center
height if both are absent. We use the cut in Figure~\ref{fig:fronts},
\begin{equation}\label{eq:slice}
      x=X+\sigma\min\{|y-H_1(X)|,|y-H_2(X)|\},
                 \qquad |\sigma|<1/100 .
\end{equation}
We buy both leaders and the individual bin leaders at $X$. For a
surviving contact of the first sign, the purchased and full graphs
give $|y_p-H_1(X)|\le|x_p-X|/20$. We also have
$|z-p|\le(30\gamma/K)|x_p-X|$. Thus $[p,z]$ stays strictly on the
side given by $x_z-X$. The same holds at the other front, even if
the fronts change order.

Each line piece passes through one of the two specified points
with bounded angular density for uniform $\sigma$. We allow the
coordinate range to extend at most one diameter beyond the projection.
The slopes, a contact of each occupied sign and the center purchases
put the front heights there within $O(s)$ of the square. This gives
the cost bound.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize,>=Latex,
  panel/.style={anchor=west,font=\sffamily\small\bfseries,text=slate},
  test/.style={draw=amber,line width=.95pt,line join=round},
  guide/.style={draw=slate!65,thin,densely dotted}]
\begin{scope}
\node[panel] at (-.15,4.46) {Two fronts in one projection};
\fill[slate!4] (0,.12) rectangle (6.77,3.82);
\path[fill=amber!11] (1.376,.12)--(1.1,.956)--(1.368,1.7695)
  --(1.1,2.583)--(1.508,3.82)--(5.865,3.82)--(5.5,2.715)
  --(5.819,1.7475)--(5.5,.78)--(5.718,.12)--cycle;
\draw[slate!55,thin] (0,.12) rectangle (6.77,3.82);
\draw[ink,thick] (0,2.55)--(6.77,2.7531) node[right] {$H_1$};
\draw[teal,thick] (0,1.0)--(6.77,.7292) node[right] {$H_2$};
\foreach \x/\j in {1.1/1,3.3/2,5.5/3}{
 \pgfmathsetmacro{\yl}{1-.04*\x}
 \pgfmathsetmacro{\yh}{2.55+.03*\x}
 \pgfmathsetmacro{\ym}{.5*(\yl+\yh)}
 \draw[guide] (\x,-.02)--(\x,3.82);
 \node[below,text=slate] at (\x,.06) {$X_{\j}$};
 \draw[test] ({\x+.33*(\yl-.12)},.12)--(\x,\yl)--({\x+.33*(\ym-\yl)},\ym)
    --(\x,\yh)--({\x+.33*(3.82-\yh)},3.82);
 \fill[ink] (\x,\yh) circle(1.65pt);
 \fill[teal] (\x,\yl) circle(1.65pt);
}
\node[text=amber] at (2.33,3.28) {one part};
\end{scope}
\begin{scope}[xshift=11.32cm,yshift=1.78cm]
\node[panel] at (-2.36,2.68) {A ring with two rays};
\def\shell#1{(18:{#1})--(28:{1.05*#1})--(47:{1.02*#1})
    --(68:{.97*#1})--(91:{1.04*#1})--(114:{.99*#1})--(136:{1.05*#1})
    --(146:{#1})--(156:{1.05*#1})--(175:{.98*#1})
    --(198:{1.01*#1})--(222:{.99*#1})--(246:{1.04*#1})
    --(268:{1.00*#1})--(292:{.98*#1})--(318:{1.03*#1})
    --(342:{1.01*#1})--(8:{1.05*#1})--cycle}
\path[even odd rule,fill=amber!11] \shell{2.14} \shell{.76};
\foreach \r in {.76,1.46,2.14} {\draw[test] \shell{\r};}
\foreach \a in {8,28,136,156,222,268} {\draw[guide](0,0)--(\a:2.44);}
\draw[ink,thick] (18:.22)--(18:2.48);
\draw[teal,thick] (146:.22)--(146:2.48);
\foreach \r in {.76,1.46,2.14} {
  \fill[ink](18:\r) circle(1.65pt);
  \fill[teal](146:\r) circle(1.65pt);
}
\fill[slate] (0,0) circle(1.35pt) node[below] {$o$};
\end{scope}
\end{tikzpicture}
\caption{Three thresholds with exaggerated slopes and sector widths.
Each cut passes through the indicated points at its prescribed
coordinate. The two segments between the fronts meet
halfway in height. In a ring the vertices between occupied sectors move along
fixed directions. The union of the two shaded parts in each
example is specified by the two outer cuts.}
\label{fig:fronts}
\end{figure}

\paragraph{Cuts in a ring.}
With the origin at $o$ let $X\in[a/100,100S]$. In type F we use
\eqn{slice} on a narrow sector about each occupied ray, with one
front repeated. In type P we use one sector around the panel
direction. Only the small-offset bins of the sector are needed.
In type P we select the two fronts in their respective chambers
before converting both to the common frame. The anchor heights
have absolute value at most $X/25+O(\gamma a)$. Sector half widths
$\alpha/20$ in type F and $1/20$ in type P suffice. By the slope
bound, each direction in such a sector meets the cut once at a
radius between $0.9X$ and $1.1X$.

We fill the angular gaps with chords, placing intermediate vertices
in independent small disks about the circle of radius $X$. We use
angular spacings between $c$ and $2c$ before perturbation and
perturbations of radius $cX/100$ with $c\ll\alpha$. There is at
least one random vertex between prescribed sectors. This gives a
simple polygon in a fixed-ratio shell. Conditional on one endpoint
of a connecting line, the other can be taken uniform in a disk of
radius $\Omega(X)$ at distance $O(X)$, giving bounded angular
density. Thus \lemref{short} applies.

For a prescribed gap on one side, we can instead use a randomly
tilted transverse line through the interpolated trace in that gap,
with comparable radii and independent small tilts on other sectors.
In each occupied sector we buy the leaders where its transverse
line meets the covering bin graphs. By \eqn{shift} and transversality,
each surviving demand and its markers stay on the same side. The
interpolated trace preserves the prescribed division even on deleted
marker positions of that list.

For balancing, we partition the directions into a bounded number
of small sectors with boundaries avoiding occupied directions by
a fixed margin. Both signs of type P lie in one sector. In a sector
carrying a constant fraction of the mass, we use a transverse line
through the centerpoint of its marks with a small random tilt.
The centerpoint is in their convex hull, at radius in $[a/4,3S]$.
The line stays at comparable radii in the sector. We retain narrow
sectors about other occupied rays with fixed gaps between prescribed
sectors, using transverse lines of small random tilt through fixed
points at comparable radii there. We complete the polygon as above
and buy crossing leaders in occupied sectors. The half-plane bound
within the chosen sector gives the claimed balance.

\paragraph{Nested cuts.}
For several thresholds we use the same front graphs, the same
$\sigma$ and sectors, and the same intervening vertices in units
of $X$. At fixed $y$ the right side of \eqn{slice} increases
strictly with $X$ by the slope bound. In a prescribed sector,
write $(x,y)=r(u,v)$ with $u\ge1/2$. The left side minus the
right side increases strictly in $r$ and decreases strictly in $X$.
Thus the intercept radius increases. For a joining chord with
endpoint radii $r_1,r_2$, a unit ray written as a positive
combination of the two unit directions with coefficients $b_1,b_2$
has intercept radius $(b_1/r_1+b_2/r_2)^{-1}$. This proves
nesting. Each threshold has the preceding marginal cost estimate,
so some joint choice attains the total bound. The comparisons at
the two bounding cuts suffice for every surviving demand and its
markers in an interval.

We may perturb within strict margins to avoid the finite points,
counting hits of closed neighborhoods before perturbation. Each
ordinary test is a global polygonal graph. A ring polygon has
radius comparable to $X$ and radial derivative $O(X)$ since its
edges make a fixed positive angle with radial directions. On a
sufficiently short angular interval, projection perpendicular to
its middle direction has derivative $\Omega(X)$. More distant
angles stay outside a ball of radius $\Omega(X)$ there. A bounded
division into arcs therefore gives the local graph property needed
for inherited boundaries in \secref{mesh}.
\end{proof}

\subsection{Refining a list}

We next compare the orders in successive epochs. In particular,
the walls of a new chart can cut across the old drawing. We need
to bound how often they can separate consecutive surviving entries.

\begin{lemma}[Inheritance]\label{lem:transfer}
With $O(1)$ more purchases and cuts per chart, each incoming side
is divided into intervals up to deletions. Each resulting side takes
at most one such interval and preserves its order up to reversal.
\end{lemma}

\begin{proof}
Consider the old $2K$-Lipschitz trace. An ordinary polygon takes
an interval. An edge at angle at least $10K$ to the old horizontal
is crossed at most once. For a closer edge the fixed disk normals
at surviving demands put the relevant coarse bin within $100K$
of tangency. An intermediate excursion across this edge would put
an endpoint within $O(Ks)$ of the edge, contradicting the $1000Ks$
clearance.

For the quadrilateral containing a contact ray in a ring, the
square edges and corner lines are transverse by angular avoidance.
Two rays of the same old sign are either separate in its projection
or belong to the same tight direction cluster by \eqn{rays}. Their
directions are within $O(\rho)$ modulo $\pi$ of the old horizontal,
so distinct rays for that sign must point oppositely. This also
handles the type P division.

\paragraph{Internal T-shaped cuts.}
In the old coordinates with the sign up, a vertical line cuts once.
For any other line of a T-shaped cut we mark its crossing abscissas
with the transverse fine bins of the old entries. At every marked
abscissa in the old frame we buy leaders of \emph{all} bins of
these entries, including tangent bins, throughout the chart.
By \eqn{shift} each surviving demand and its marker agree relative
to every marked abscissa.

Suppose in one interval a demand $p$ is above the line and another
$q$ below. If $p$ belongs to a transverse bin, its full graph lies
above the line there. The crossing purchase is therefore above
the line at $q$, which is impossible. For a tangent bin of $p$,
let $h$ be signed perpendicular distance, positive above. With
$R=\max(R_p,R_q)$ and $e=o+\Delta_j v_j$ as in the wall test,
coverage at $p$ and avoidance of the purchase at $q$ give
\[
 0<h(p)\le h(e)+H,\qquad 0>h(q)\ge h(e)-H,\qquad
 H=2\eta(R+|\Delta_j|).
\]
These inequalities follow by projecting on the line normal in
the bin coordinates. Thus $|h(e)|\le H$ and both distances are
at most $2H$. As in the wall test,
$|\Delta_j|\le2(|h(e)|+|h(p)|+R)$, contradicting \eqn{clear}
at the larger endpoint. The argument applies first to the
crossbar, then to the stem in its proper half.

\paragraph{Uniqueness of the source.}
Orders transferred to a given side agree up to reversal throughout,
since the old and new projections are close modulo $\pi$ by the
fixed normals at the demands. Opposite old signs cannot supply the
same new sign. Two distinct type F rays cannot both feed one side.
A change of center gives diameter at most $\omega|p-o|$, and at
the same center each new side uses one narrow ray. Finally we use
\lemref{cut} to separate nonconsecutive sublists on a side. These
cuts also give intervals on the other side.
\end{proof}

\section{Earlier separations and later enclosures}\label{sec:past}

A disk can have entries on both sides of a cut and later lose
every entry on one side. If a new label then encloses a surviving
entry of the disk, the planar drawing also constrains the positions
of the deleted entries. This observation will give the two history
bounds needed for \lemref{gap} and \lemref{repeat}.

\paragraph{Pockets and nonalternation.}
For two occurrences of $A$ on a rail, we close the intervening arc
by the two attachments and the simple path in the star of $A$.
This Jordan polygon bounds a \emph{pocket}
(Figure~\ref{fig:pocket}). At an intervening marker of $D\ne A$
on an upper rail, the upward half-line crosses the polygon once.
At a marker outside the interval it misses the polygon.

To verify this, any point of the star path in such a column is
below the rail. Following its segment to the corresponding endpoint
of $A$ stays within the rail's projection and misses the rail. The
path is even below the marker of $D$, since it misses the attachment
of that marker. Distinct markers have distinct columns by
\eqn{trace}. Thus an intervening marker puts the \emph{whole} star
of $D$ inside, including its earlier markers. In particular the
word of labels is nonalternating. The slope of the rail and the
two star segments bound the diameter of the pocket by $O(r_A)$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\sffamily\footnotesize,
 rail/.style={draw=ink,line width=1.4pt,line cap=round},
 star/.style={draw=amber,line width=1.05pt,line cap=round},
 old/.style={draw=teal,line width=1.05pt,line cap=round},
 thread/.style={draw=slate,line width=.8pt},
 oldmark/.style={circle,fill=teal,inner sep=1.7pt},
 newpoint/.style={circle,fill=amber,inner sep=1.7pt}]
\begin{scope}
\node[anchor=west,font=\sffamily\small\bfseries,text=slate] at (-.16,4.78) {One rail};
\coordinate (cA) at (3.25,.44);
\coordinate (a) at (1.02,3.46);
\coordinate (b) at (5.48,3.51);
\coordinate (cD) at (3.12,1.88);
\coordinate (z) at (2.70,3.52);
\coordinate (h) at (4.05,2.82);
\path[fill=teal!8] (cA) -- (a) -- (1.02,3.98) -- (2.70,4.05)
   -- (4.58,3.94) -- (5.48,4.01) -- (b) -- cycle;
\draw[rail] (.12,3.97) -- (1.02,3.98) -- (2.70,4.05) -- (4.58,3.94) -- (5.48,4.01)
  -- (6.24,4.00) node[right,text=ink] {$U$};
\draw[star] (a)--(cA)--(b);
\draw[thread] (a)--(1.02,3.98) (b)--(5.48,4.01) (z)--(2.70,4.05);
\draw[old] (z)--(cD)--(h);
\node[newpoint,label={[text=amber]below left:$A$}] at (a) {};
\node[newpoint,label={[text=amber]below right:$A$}] at (b) {};
\node[oldmark,label={[text=teal]below left:$D$}] at (z) {};
\node[oldmark,label={[text=teal]below left:$c_D$}] at (cD) {};
\node[newpoint,label={[text=amber]below:$c_A$}] at (cA) {};
\draw[teal,fill=white,line width=.85pt] (h) circle (.06);
\node[anchor=south west,inner sep=2pt,text=teal] at (h) {$h$};
\draw[slate,thin,->] (1.46,1.10)--(2.1,1.10)--(2.88,1.43);
\node[anchor=east,text=slate] at (1.45,1.10) {pocket};
\end{scope}
\draw[slate!25] (7.12,.12)--(7.12,4.91);
\begin{scope}[xshift=7.68cm]
\node[anchor=west,font=\sffamily\small\bfseries,text=slate] at (-.16,4.78) {Two rails};
\coordinate (u1) at (1.00,3.43);
\coordinate (u2) at (1.00,1.06);
\coordinate (v1) at (5.55,3.43);
\coordinate (v2) at (5.55,1.06);
\coordinate (ca) at (3.38,3.02);
\coordinate (cb) at (3.32,1.48);
\path[fill=teal!8] (.5,3.43)--(u1)--(ca)--(v1)--(6.05,3.43)--(6.05,1.06)
   --(v2)--(cb)--(u2)--(.5,1.06)--cycle;
\draw[rail] (.5,.22)--(.5,3.97) node[above,text=ink] {$U$};
\draw[rail] (6.05,.22)--(6.05,3.97) node[above,text=ink] {$V$};
\draw[star] (u1)--(ca)--(v1) (u2)--(cb)--(v2);
\draw[thread] (.5,3.43)--(u1) (6.05,3.43)--(v1)
   (.5,1.06)--(u2) (6.05,1.06)--(v2) (.5,2.41)--(1,2.41);
\foreach \i in {u1,u2,v1,v2} {\node[newpoint] at (\i) {};}
\node[newpoint,label={[text=amber]above:$c_A$}] at (ca) {};
\node[newpoint,label={[text=amber]below:$c_B$}] at (cb) {};
\draw[old] (1,2.41)--(2.55,2.22)--(3.78,2.49);
\node[oldmark,label={[text=teal]above right:$D$}] at (1,2.41) {};
\node[oldmark,label={[text=teal]below:$c_D$}] at (2.55,2.22) {};
\draw[teal,fill=white,line width=.85pt] (3.78,2.49) circle (.06);
\node[anchor=west,inner sep=3pt,text=teal] at (3.78,2.49) {$h$};
\end{scope}
\end{tikzpicture}
\caption{Two uses of the fixed stars, shown schematically.
On the left a new label $A$ surrounds an old occurrence of
$D$ on a rail. On the right two labels $A,B$ give consecutive
links between rails in a bundle. In either shaded region,
once the attachment of $D$ enters, the whole star of $D$
lies inside, including a marker $h$ that may have disappeared
from the current orders. The gray segments connect current
markers to the rails.}
\label{fig:pocket}
\end{figure}

\paragraph{Flags on free disks.}
We mark certain free disks at a cut with a \emph{flag}. An attachment
is \emph{regular} if its disk had no flag before attachment, and
\emph{exceptional} otherwise. Actual geographic splits cause flags
even if a branch later vanishes.

At an ordinary cut we flag disks using the charges of \lemref{short}.
These include all disks of radius at least a small fixed multiple
of the scale that meet the chart, and smaller disks whose sufficiently
large fixed concentric enlargements reach the cutting segment. In
a ring we use the same rule at each shell of radius $R$, including
both square interfaces, counting large disks meeting $B(o,C R)$
for a sufficiently large constant $C$. Both incident tests apply
at a mesh boundary. For a part clipped by earlier tests we can
use the first boundary reached from the demand. We count the
type P split as in \secref{ring}.

\subsection{A projection bound in a ring}\label{sec:raytest}

An enlargement of a disk far out in a long ring can reach the
central hole even if the disk itself stays far away. To handle
this case we use an extra flag at each shell, including the inner
interface for opposite rays. The next lemma describes the disks
that escape this flag.

We center coordinates at $o$, with a small-offset tangent pointing
right and its bin pointing up. For the center leader $U$ and its guard
$H$, let $e_J$ be the rightward unit tangent to $J\in\{U,H\}$ at
column zero. The two projections below are $x\mapsto(x-o)\cdot e_J$. Both directions are within $O(\gamma)$ of
horizontal. The corresponding heights at zero are $O(\gamma a)$
and $O(\gamma a+\lambda r_U)$, as in the proof for the central
division of type P.

\begin{lemma}\label{lem:ray}
Fix a large $N$ and let $R$ lie between a small fixed multiple of
$a$ and a large fixed multiple of $S$. Except for free disks of
total weight $O_N(d)$ the following holds. Suppose $A$ of radius
$r$ contains a surviving demand $p$ of the ring at distance at
least $N'R$ from $o$, for a sufficiently large fixed $N'$. Assume
$p$ points within $1/100$ of right, $n_A(p)$ within $1/100$ of up,
and $|p-c_A|\ge(1-\lambda)r$. Then $c_A$ projects beyond $NR$ in
one of the two projections. Every surviving demand $p'$ of this
ring in $A$ has horizontal coordinate above $|p'|/20$.
\end{lemma}

\begin{proof}
We use the tangent of $J=U$ if $r\le r_U/8$ and of $J=H$ otherwise,
rotating it to the horizontal while keeping the origin fixed. The
top of $J$ is at $(j,u)$ with $|j|,|u|\le b$, where $b$ is a large
constant times $R$ in the first case and a large constant times
$R+\lambda r_U$ in the second. We take $b\ge NR$. The grid bound
allows us to set aside disks meeting the ring with $r\ge S/20$
and disks meeting $B(o,3b)$ with $r\ge b$. We now have $r_J\ge8r$.
For $p=(t,y)$ the assumptions give
\[
       t\ge100b,\qquad |y|\le t/40,\qquad y-y_{c_A}\ge0.9r.
\]
For the first inequality we choose $N'$ large. If it still fails,
we are in the second case with $\lambda r_U\ge R$. The grid bound
applies again since $r>r_U/8=\Omega(b)$ and $|p|\le200b$.

For $t>3r$ the diameter bound suffices. Otherwise $c_A=(l,k)$
satisfies $|l|\le4r$, $-1.1r\le k\le-0.8r$ and $b\le3r/100$.
By the grid exclusion $|c_A|>r+3b$. For a surviving demand
$p'=(x,z)\in A$, including $p$ itself, put $v=x^2+z^2$.
Since $p'$ avoids $J$,
\[
 z\ge u-\frac{(x-j)^2+(z-u)^2}{2r_J}
         \ge-b-\frac{v+2b^2}{8r}.
\]
Membership in $A$ now gives
\[
 2lx> v+6rb-2kz
 \ge v+6rb-2.2r\left(b+\frac{v+2b^2}{8r}\right)
 >0.7v+3rb.
\]
At $p$ this implies $l>0.35t>b\ge NR$. Thus every $p'$ has $x>0$,
and $z\le5x$ for $z\ge0$ since $lx+kz>0$. For $z<0$,
\eqn{cone} at the original center gives
$z\ge-O(\gamma)(|p'|+a)\ge-|p'|/20$. Undoing the rotation proves
the assertion.
\end{proof}

\paragraph{An escape path.}
We flag the exceptions in \lemref{ray}. Consider one rail in a
later descendant of this ring. Its demands have directions from
$o$ within $10^{-3}$ of one another. The rail between two markers
and their attachments stay within this tolerance and at distance
at least half the smaller demand distance. For an unchanged center
this follows from the narrow ray estimate in \secref{cuts}.
Otherwise, at the first change of center, the diameter and local
scales are at most $\omega$ times the demand distances. The
conclusion follows from nonincrease of scale, \eqn{shift} and the
rail slope thereafter. If an entry on this rail survived from the
earlier ring, the fixed disk normal at its demand therefore puts
all current demands of the rail within $1/200$ of its old tangent
ray and their winning normals within $1/200$ of its old bin normal.

Consider a pocket, or a polygon with two rails and two joining star
paths as in Figure~\ref{fig:pocket}. Suppose the first rail contains
such a surviving entry, the path labels were free in the earlier
ring and avoided the extra flags at $R$, and all their endpoint
demands are farther than $N'R$. We orient the earlier tangent along
the entry's ray. At the first rail \lemref{ray} applies to each
path label, by \eqn{normal} at its later attachment. Each center
projects beyond $NR$ in its chosen projection. If there is another
rail, its endpoint demands all point right with horizontal component
greater than $1/20$ of their distance. Increasing $N'$ as needed,
both rail arcs and their attachments project beyond $NR$ in both
projections. Each star path does so in its own projection. From
any point whose two projections are at most $NR$, a leftward
half-line therefore escapes without meeting the polygon. Such
a point cannot lie inside.

\subsection{The cost of later enclosures}

A letter stays \emph{local} until it separates onto distinct lists.
For local letters the bound below controls the weight of later
enclosing labels. For a letter that has split, it identifies the
history that each later enclosing label must have.

\begin{lemma}\label{lem:protect}
If a newly attached label $A$ encloses $D$, every earlier split
of $D$ along that lineage while $A$ was free required a flag on $A$.
For a single local letter or a group of local letters spanning
a common gap at epoch $i$,
the regular letters born at $t>i$ that ever enclose a still local
member weigh in total
\begin{equation}\label{eq:late}
                           O(2^{t-i}d_{t-1}),
\end{equation}
where $d_j$ is the depth bound of the remaining items at epoch $j$.
\end{lemma}

\begin{proof}
For the first assertion let $h$ be a historical marker of $D$ in
another part at a split. For the second let $h$ be the last marker
of a group member before the gap, or the marker of a singleton.
Every member has markers bracketing $h$, allowing equality.

By \lemref{transfer} any later enclosure already holds at the
birth of $A$. Its pocket contains the historical marker, or both
bracketing markers of the enclosed $D$. In either case each endpoint
demand of $A$ is within $C'r_A$ of $h$, by the pocket diameter and
the old trace estimate \eqn{trace}.

\paragraph{Cuts separating $h$ from the endpoints.}
We count hits on closed cutting boundaries. An ordinary cut
separating $h$ from the endpoint demands or passing through $h$
would have flagged $A$. For a shell of radius $R$ about
$o$ we consider the entire polygonal test, ignoring old clipping.
Its inner part is within $C_{\rm sh}R$ of $o$ and its outer part
outside $R/C_{\rm sh}$ for an absolute $C_{\rm sh}$. If $r_A<cR$
the enlargement charge suffices. Otherwise the grid flags $A$
when an endpoint demand is within $N'R$. This leaves only the case
of two far endpoints with $|h-o|\le C_{\rm sh}R$.

We apply the escape argument with $N>C_{\rm sh}$, using the entry
of $D$ that survives to the enclosure. The old list containing the
bracketing markers is ordered in both indicated projections with
the same orientation, by the fixed normal of that entry and
\eqn{trace}. One of these markers therefore has both projections
at most $C_{\rm sh}R$, which is impossible inside the pocket.
For a single historical marker, $h$ itself gives the contradiction.

If the separation is onto opposite rays, we take $R=a$. The
other marker has both projections negative. The same argument
applies, and for $r_A<cR$ the pocket is too small to reach it.
A single label has only one bin in a ring, so visits to two rays
of that bin are on nearly opposite rays. This proves the first
assertion.

\paragraph{Summing over descendants.}
In the second assertion $h$ must follow the geographic tests of
the two demands, allowing either answer at a type P division.
We give $h$ a fixed answer at equality. Except at the type P
division the preceding argument rules out equality as well as
separation for an unflagged $A$. We ignore any coverage of $h$
in making this comparison. From the
time of observation to just before epoch $t$ there are at most
$2^{t-i}$ choices of atom, since there is at most one such division
per epoch. In each, $A$ was free at the preceding depth bound.

If $r_A$ is sufficiently small relative to the local scale at an
endpoint demand, an available item of radius between $(C'+2)r_A$
and $2(C'+2)r_A$ covers $h$. Its weight is $\Omega(w_A)$.
Otherwise the grid bound applies in an ordinary chart. In a ring
we first count $r_A\ge S/20$ by the grid and put
$R=\max(a,|h-o|)$, at most $(2+C'/20)S$. The remaining radii
satisfy $r_A=\Omega(R)$ since $|h-o|\le |p-o|+C'r_A$ at the
endpoint demand $p$. If either endpoint demand is within $N'R$ of $o$, we use the
grid. Otherwise both are farther than $N'R$, and we use the
same escape argument, now applying the weight estimate of \lemref{ray} at this fixed $R$ whether or not
a cut was made there. The total is $O(d_{t-1})$ per atom over all
bins and orientations, proving \eqn{late}.
\end{proof}

\section{Exposed labels and pairs of sublists}\label{sec:pairs}

A regular label starts local. At its first separation onto distinct
sides it becomes \emph{exposed} permanently. Our aim is to coordinate
the two sides of a label at this first separation. To do so, we
need to control both the number of pairs of sides and the order
of the labels on each pair.

We count the initial subdivision through the visit cuts below as
a single step. Thereafter we record separations at each cut on
entries surviving the purchases defining that cut. For a final
simultaneous family of cuts we use the lists after the purchases
for their bounding intervals. The historical markers remain in
the drawing even if the next operation empties a side. An
\emph{inherited} exposed letter was exposed in an earlier epoch.

\begin{lemma}\label{lem:visit}
A number of cuts linear in the number of rails suffices to ensure
that no regular letter encloses an exposed regular letter. This
property persists through further subdivisions. In any subdivision
the sum of degrees of labels visiting at least three sides is linear
in the number of sides, including exceptional labels. Degree counts
distinct sides.
\end{lemma}

\begin{proof}
After any subdivision of the rails, contracting rails and stars
gives a plane graph. For labels of degree at least three, keeping
one edge per incidence gives the degree bound by bipartite planarity.
For degree two we suppress the label vertices and delete parallel
edges. The resulting simple plane graph has only linearly many
different pairs of rails.

We start with separate rails after \lemref{transfer}. For a regular
label of degree at least three we cut just before its first visit
on each rail. For each ordered neighboring pair $U,V$ of rails
joined by degree-two regular labels, we cut on $U$ just before
the first visit to $V$ and just before the first such visit by
a different label, if any.

To see why two cuts suffice for the pair, suppose $A$ brackets
a visitor $D\ne A$. Its pocket contains the star of $D$ and hence
the whole of $V$. Every other visitor to $V$ apart from $A$ enters
this pocket. One of the two cuts therefore breaks the enclosure.
For higher degrees the cuts at the labels' own first visits have
the same effect. We omit cuts at a list start and apply \lemref{cut}
on the original orders, treating purchases as deletions. A new
separation on a single rail cannot leave an enclosure by
nonalternation.

For an earlier exposed letter, enclosure by an old letter
contradicts the induction hypothesis on the preceding side by
\lemref{transfer}. Enclosure by a new regular letter is excluded
by \lemref{protect}. The earlier separation was either a geographic
cut or a separation onto opposite rays of a ring. A single label
cannot have opposite signs within one chamber or one type P half.
Different chambers meeting the same panel use separate rays or
signs.
\end{proof}

In particular, exposed regular spans on one side are disjoint.
A cut can therefore end the coordination of a divided exposed span
at cost $O(d)$ per side. Consider the lists after the visit cuts
and any further preliminary cuts. For each label newly exposed in
this epoch and still using exactly two sides, we choose a
representative on each and plan a link. At higher degrees we
allow independent payments.

\begin{lemma}\label{lem:bundles}
With $n$ sides in the parent, the new links form $O(n)$ pairs of
sublists, consecutive among new representatives on each side and
matched monotonically. In the lists restricted to new representatives
and any subset of the inherited exposed occurrences, there are $O(n)$
changes between these two kinds.
\end{lemma}

\begin{proof}
The representative paths through stars give a plane multigraph
on the sides. In each component we collapse parallel edges bounding
empty digons until none remain. Euler's formula leaves linearly
many edges. Undoing a collapse joins consecutive lists at the two
ends in opposite rotational orders. Splitting at the seams of the
linear orders and their images gives linearly many monotone pairs
of sublists, which we call \emph{bundles}. This argument works
on any subset of the links.

We prove the bound on changes separately for old labels and
newly attached ones. For an old label first separated now, its
two representatives came from one preceding side. No inherited
occurrence was between them by \lemref{visit}. Thus for a fixed pair
of intervals of the preceding side the new representatives on
either interval are uninterrupted by inherited occurrences.
There are linearly many neighboring pairs.

\paragraph{Polygons between successive links.}
Consider just the links of newly attached labels. In one monotone
bundle between $U,V$, successive paths bound a polygon with the
two intervening rail arcs (Figure~\ref{fig:pocket}). Except for
at most one gap per bundle the intervening attachments lead into
the bounded interior. To see this, retain just these rails and
the bundle. On either rail the continuations of the rail lie on
the side opposite the intervening attachments, since all attachments
approach from the same side. A third path connects the continuation
sides. The other component is a face, and these faces are distinct,
with at most one unbounded. For two paths we omit the only gap.
Thus an intervening inherited entry puts its whole star inside,
including a marker $h$ on the other side of its earlier separation.

\paragraph{Diameter of a polygon.}
After $O(1)$ subdivisions per bundle, the polygon for labels $A,B$
has diameter at most $C\max(r_A,r_B)$. For two intervals on one
rail we can use a separating column, since each label reaches
both sides. Otherwise the two convex chambers are disjoint, as
a label cannot use the two signs of one chamber. A supporting
edge line of one chamber separates it from the other. This follows
by taking an edge of the Minkowski difference separating it from zero.

On the supporting chamber, each representative and its demand
are within $2r_D$ of the line, since the disk crosses it. In a
transverse bin the demand lies in the $O(\gamma)$ cone from the
crossing and hence within $O(r_D/\eta)$ of it. In a tangent bin
the clearance test \eqn{clear} and avoidance of the reference
leader give distance at least $10^4\eta R_p$ from the line, so
the demand is within $O(r_D/\eta)$ of the reference center.
We subdivide according to the nearest such anchor in rail abscissa,
splitting also at the images on the other rail. Consecutive markers
are now within $C(r_A+r_B)$ of each other by \eqn{trace}. The
two disk diameters give the other spacing, and the rail slopes
prove the polygon bound.

\paragraph{Excluding an intervening inherited entry.}
With the diameter bound, an earlier ordinary cut separating $h$
from the present demands would have flagged the larger of $A,B$.
For an earlier shell of radius $R$ about $o$ we use a grid counting
radii at least $cR$ meeting $B(o,100N'R)$ for sufficiently small
fixed $c$. This includes $R=a$ for opposite rays. If both radii
are below $cR$, the diameter bound gives the enlargement flag for
the larger disk at the shell and precludes reaching an opposite
ray. If all four demands are beyond $N'R$, the escape argument of
\secref{raytest} excludes $h$, whose two projections are at most
$C_{\rm sh}R$.

In the remaining case, say $B$ has radius at least $cR$ and $A$
has an endpoint demand within $N'R$. Both $B$ demands are beyond
$100N'R$ while $r_A<cR$ puts both $A$ demands within $(N'+1)R$.
On each of $U,V$ this disparity requires a ring continuing $o$,
since at the first center loss all distances agree within a
factor two by \lemref{mesh}. Both rings contain the circle of
radius $10N'R$, so they are the same chart. All four demands
were on the outer side of the shell or on one side of the earlier
ray separation, hence at distance at least $R/C_{\rm sh}$.
The two $A$ demands therefore differ in direction by
$O(c C_{\rm sh})\ll\alpha$. They belong to the same type P half
and sign or the same type F ray. Thus $U,V$ are disjoint intervals
of a single outward order. Both $A$ markers precede both $B$
markers by \eqn{shift}, impossible with one of each on each
interval.

This bounds the number of gaps of the inherited list occupied
by newly attached representatives. The new representatives of previously attached labels and those
of newly attached labels together occupy at most the sum of the
two bounds on gaps in the inherited list.
\end{proof}

\section{Transferring links and subdividing strips}\label{sec:align}

We now apply the strip construction of \secref{matching}. The two
issues are how to transfer links when many entries of a list have
disappeared, and how to implement the rank cuts of all $m$ versions
by a common subdivision of the plane.

We use the same versions throughout. Each incoming atom has at most
two ordered sides. In each atom we carry out the construction through
\lemref{visit} and the preliminary cuts specified in \secref{prices}.
The price of a live light disk is below $d$, and the total price of
local regular labels spanning any gap on a side is at most $s$, where $s\ge d$.

The new pairs of \lemref{bundles} lie within individual parents.
Old pairs that are still protected may now connect different atoms.
We give the same maps to every version of \lemref{match}. Each
real pair requests a link just once, at insertion, of weight equal
to the price of its label. When we \emph{release} a pair we allow
independent copies. In the list count before masks, this costs at
most one extra price. We account for mask multiplicities separately
in \secref{finish}.

\subsection{Designated positions and their intervals}

At insertion we designate one marker per end of a pair. Even if
the marker vanishes we retain its position in the order. On each
side we maintain disjoint closed intervals, one per protected end,
spanning the designated position and all markers it represents.
Each such interval, called a \emph{carrier}, must stay inside the
parameter interval of its atom.

If an end vanishes entirely the pair is no longer needed. For an
old end divided by the preliminary cuts, we release the pair.
By \lemref{transfer} and disjointness the cost is $O(d)$ per
subdivision position, counting extra incidences as well. We now
cut at the changes in \lemref{bundles} using the occurrences of
inherited protected ends. By \lemref{visit} the spans on a side
cannot straddle one another. Thus on each side of a resulting
\emph{zone} there are only old ends, only new ends, or neither.
A transverse cut may divide a span on the other side, in which case
we release its pair at cost $O(d)$ per cut. For local letters newly
separated after the preliminary cuts we pay directly for extra
parts, at most $s$ per side per cut. These letters need no new links.

We take a snapshot after these purchases and deletions and use it
for all three steps below.
\begin{enumerate}
\item On each side with old ends we take the interval from the
first to the last surviving marker of these ends in the preceding
coordinates. We release pairs with designations outside the interval.
There are at most two such designations per interval, since the
carrier must contain one of its extremes. We do this just once,
keeping the snapshot intervals even after releases.
\item We restrict the old maps at both ends to the snapshot
intervals. Intervening maps remain as auxiliary links even where
there is no longer a request. Apart from old endpoints, a new
interval endpoint cuts at most one map per port. Every required
old tie remains, and intervals from the same old side are disjoint.
A port without a snapshot interval retains no old maps.
\item For new pairs we designate any surviving markers. Changing
representatives does not alter the order of exposed ends. We
restrict the monotone list pairs of \lemref{bundles}, splitting at
zone boundaries and the corresponding positions in the mates.
Strictly monotone interpolation from first to last designation,
allowing singletons, gives maps with disjoint port domains.
\end{enumerate}

When moving an interval to new coordinates we interpolate monotonically
between the retained markers of the old ends, placing vanished
designations in the gaps in their old order. This preserves
disjointness. At each subsequent threshold we release a link if the
cut divides its carrier, even if it merely separates the designation
from all surviving markers. This costs $O(d)$ per side per threshold,
including at the final subdivision.

\subsection{Tracks, bridges and the transfer condition}

A zone ordinarily gives one track with the two sides as ports.
If a passage from one port to the other would violate the transfer
condition, we use two tracks on the same interval instead. Each
uses one port for its side. A map joining the spare ports at
identical parameters is called a \emph{bridge}. It is a full step
in \lemref{match} and can be missing in some versions.

When choosing fresh axes we use the panel projection. In type F
we use a common middle direction for two rays at angle at most
$1/200$. For rays farther apart, called \emph{separated} rays, we
use the two individual radial projections even on one track. All
projections are unit projections. An inherited axis allows a common
translation and simultaneous reversal on its two ports. In a ring
the center $o$ has value zero and the orientation is outward.
The two ports of an old passage are never adjusted independently.

We use the following rules to satisfy the transfer condition
of \lemref{match}.
\begin{enumerate}
\item With at most one inherited side we use one track and fresh
axes, moving the old interval monotonically. No old walk continues
across it.
\item On first entering a ring center with two inherited sides
on separated type F rays we start a new bridge. This includes
two intervals from the same old side. We choose the two radial projections
afresh, move the intervals independently and use $[a/100,100S]$ as common parameter range.
\item Otherwise, for opposite ports of a single old track we retain
the old axes and coordinates, with empty margins if needed. Wherever
both ports carry old links they were already opposite.
\item For two arms of a continuing bridge we retain the old
projections and keep the bridge just on the intersection of the
two old intervals (Figure~\ref{fig:bridge}). We make aligned
physical cuts at both ends of this intersection, even at existing
zone ends, including the endpoints even for a singleton. Each
flank needs only one track, since the two old port ranges there
are disjoint. An empty intersection requires just one track
everywhere. Disjointness on either old side prevents any restriction
from duplicating a bridge step.
\end{enumerate}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\footnotesize,>=Latex,
  label/.style={anchor=east,text=slate},
  upper/.style={draw=ink,line width=1.2pt},
  lower/.style={draw=teal,line width=1.2pt},
  stop/.style={draw=amber,densely dashed,line width=.8pt}]
\fill[amber!8] (6.07,.1) rectangle (9.79,3.85);
\draw[slate!45,thin] (2.08,3.12)--(13.58,3.12)
               (2.08,1.99)--(13.58,1.99);
\node[label] at (2.03,3.12) {First arm};
\node[label] at (2.03,1.99) {Second arm};
\draw[upper] (2.78,3.12)--(9.79,3.12);
\draw[lower] (6.07,1.99)--(12.54,1.99);
\foreach \x in {6.07,9.79} {\draw[stop] (\x,.08)--(\x,3.76);}
\foreach \x in {6.07,6.69,7.31,7.93,8.55,9.17,9.79}
    {\draw[slate!75,thin] (\x,1.99)--(\x,3.12);}
\fill[ink] (2.78,3.12) circle(2pt) node[above] {$l_1$};
\fill[ink] (9.79,3.12) circle(2pt) node[above right,inner sep=4pt] {$h_1$};
\fill[teal] (6.07,1.99) circle(2pt) node[below left,inner sep=4pt] {$l_2$};
\fill[teal] (12.54,1.99) circle(2pt) node[below] {$h_2$};
\node[anchor=south,text=amber] at (7.93,3.16) {Retained bridge};
\draw[slate!60,thin] (2.08,1.21)--(5.83,1.21)
   (10.03,1.21)--(13.58,1.21);
\draw[ink,thick] (6.33,1.42)--(9.53,1.42);
\draw[teal,thick] (6.33,1.00)--(9.53,1.00);
\node[label] at (2.03,1.21) {New tracks};
\node at (3.97,.52) {one track};
\node at (7.93,.52) {two tracks};
\node at (11.81,.52) {one track};
\end{tikzpicture}
\caption{Continuing a bridge at the same center. The two old
sublists occupy $[l_1,h_1]$ and $[l_2,h_2]$ with the old projections.
Aligned cuts at $l_2$ and $h_1$ keep the bridge on their closed
overlap. The vertical segments show a sample of the identity
links. Each flank can carry old links from only one arm.}
\label{fig:bridge}
\end{figure}

To verify that these cases are exhaustive, first consider a single
old side. The fixed normals of its demands prevent it from supplying
opposite signs, and the derivative test after \eqn{rays} prevents it
from supplying two nearby type F rays. Upon loss of a center the
new chart can meet at most one old type F ray by \lemref{mesh}.
At a continuing center one old ray cannot supply two new type F
rays. Thus the second rule covers every case requiring a fresh bridge.

Between fresh choices of axes, while both sides are inherited,
their protected marker sets can only shrink, up to an exchange of
sides. For a passage into
or out of one type P half at the same center, the demands in the
two sublists have directions within $6\alpha+O(\gamma)$ of one
another. They already had these directions at the last choice of
projections there, so the projection is common. In particular two
separated bridge arms cannot pass together to type P or to a
changed center.

More generally, each inherited side in the snapshot has an actual
marker. Its disk normal at its demand is fixed. The last chosen
projection was within $1/100$ of the corresponding tangent modulo
$\pi$, and the present axis is within $O(\alpha+\rho)$ of this
tangent. Thus errors do not accumulate and the $1/50$ tolerance
in \lemref{cut} suffices. An auxiliary interval without real ends
cannot justify inheritance at the next snapshot.

\subsection{A common subdivision for all versions}

We apply \lemref{match}, including the requests on fresh bridges
described below. All the restrictions above are common to the
versions, although a particular version may already lack a link.
Let $q$ count the preceding descriptions, preliminary subdivisions,
zones and incoming list pairs. The new descriptions have size
$O_m(q)$. We need an additional local bound. Each slab must use
boundedly many physical intervals \emph{even after the cuts of the
other versions}.

Our initial cut positions are the endpoints of zones, rows and
common maps. A cut of a strip into slabs adds the endpoints
describing the rank prefix on its rows. Each such physical position
marks its tracks in every version, using the same parameter on both
arms of a bridge. We also mark all direct images and preimages
under incident common maps on all corresponding tracks, including
both one-sided limits if needed. These extra marks require no
further propagation or physical cuts. We use the common maps even
on cyclic strips, ignoring any version's suppression of individual
returns. We count a mark just once per position per track in each
version.

A rank cut adds at most $C_m$ marks over all versions by
\lemref{match} and disjointness of port intervals. We choose
$B_m>C_m$ also bounding tie size. In a slab with more than $3B_m$
marks we cut just after the first rank at which its prefix has
at least $B_m$ marks, finishing the tie. Both new slabs have at
least $B_m$ marks. After $k$ cuts the $k$ slabs ending at those
cuts are distinct, so
\[
                k B_m \le O_m(q)+k C_m .
\]
It follows that $O_m(q)$ cuts suffice. Each slab has boundedly
many row intervals, and every interior physical cut on them is
a mark. Every interior cut in an image contributes a mark back
on its source. Hence each slab uses $O_m(1)$ common intervals.
For counting we restrict each map to a source interval and split
it at preimages of target boundaries. There are only $O_m(1)$
pieces per source interval by the inverse marks, and each piece
maps into a single target interval. This requires no further
physical cuts.

We implement the common subdivision by the simultaneous cuts
of \lemref{cut}. The marker coordinates, designations, bridge
requests and description endpoints form a finite set. To respect
their prescribed endpoint memberships we cut in adjacent gaps,
arbitrarily close to the endpoints. This also implements a singleton.
Intersecting each interval's geographic part with its parent and
removing purchases gives a child atom. An interval with no tracked
position can still receive demands and retains its prescribed slab.

\subsection{Masks and the history of a piece}\label{sec:masks}

For all fresh bridges of one ring we choose a common line through
$o$ separating the rays with a fixed angular margin and avoiding
all demands. Excluding finitely many directions costs no angular
measure. We retain this line on all continuing parts of the bridges
even if no version uses it at first. Each continuing ray
has a snapshot marker from its original ray and angular width much
smaller than the margin. If a version assigns the two tracks in
an atom to different slabs, we divide the atom between them by
this line, including all demands off the rays. Otherwise the whole
atom goes into one slab. Such half-plane tests, called \emph{masks},
affect only the partition tree of that version. Its pieces are the
successive intersections of slab partitions, so separated demands
never merge. The common geometry and accounting ignore masks.

\paragraph{Number of relevant lines.}
At most three lines matter on a history. A line is relevant while
it separates some demands of the common atom. Before constructing
the mesh we place negligible sites at all pairwise intersections
of inherited lines. We choose each fresh line at angle at least
$\beta$ to each relevant old line, for a small fixed $\beta$ leaving
constant angular freedom. The intersection of two relevant lines
is within $O(1/\beta)$ chart diameters, since both lines cross the
convex hull of the demands.

Consequently an ordinary chart sees at most one inherited line.
In a ring the intersection must lie within a tiny fraction of the
inner radius of its center. When that center is lost the next chart
is too small to retain both lines, by \lemref{mesh}. At most one
line was added while that center persisted. Thus at most two arrive
on entry to a new center and at most one more is added. This proves
the assertion by induction, with $\beta$ fixed before the mesh.
The eight possible sign patterns bound the number of pieces of an
atom in a version.

\paragraph{Cost of a bridge.}
We account for masks on each free disk until its first flag or
common separation. Until then the disk has just one lineage.
A separation counts even at the subdivision into zones, before
joining, regardless of later purchases. In each epoch, for a disk
$D$ still under consideration in a fresh bridge zone, we choose
one surviving demand $p_D$ in it and put $X=|p_D-o|$. Fix
$0<\delta<1/100$.
\begin{itemize}
\item If $r_D<\delta X$, we charge $w_D$ in every version when the
line hits $D$. We choose the line for the ring so that these charges
total at most twice their expectation under uniform angle in the
allowed set.
\item Otherwise we make a request of weight $w_D$ at coordinate
$X$ of the new bridge. We charge its price in a version if rejected.
The coordinate $X$ stays fixed as long as the bridge and disk
continue.
\end{itemize}

The first case costs $O(\delta W)$ in total. In the second case
the total \emph{requested} weight is $O((1+\log(1/\delta))W)$.
For both estimates, consider a demand $p_*$ present in $D$ at its
last counted use. Over successive fresh centers its distances
$R_*=|p_*-o|$ decrease by factors of at least four, by center loss
and scale monotonicity. At every use $|R_*-X|\le2r_D$.

In the first case the preceding value of $X$ is at least
$4(X-2r_D)-2r_D\ge2X$. The hit bounds $O(r_D/X)$ therefore sum
backwards to $O(\delta)$. This sum of deterministic bounds permits
adaptive choices of centers. In the second case
$R_*\le(2+1/\delta)r_D$. Once $R_*<r_D$ the next center loss flags
$D$ by the large-disk grid in the first small chart, allowing at
most one last use there.

\paragraph{Loss of a requested coordinate.}
While an accepted coordinate is retained, both tracks of its common
interval have the same slab, so the bridge cannot separate the disk.
If a demand $p$ continues on this bridge but $X$ is lost, an aligned
endpoint or a final threshold at some $Y$ separated the nominal
coordinate from the physical demand. This includes the square
interfaces on reentry at the same center. Both aligned endpoint
cuts restrict a continuing bridge even if earlier cuts have already
shaped the zone. An old atom endpoint alone cannot lose $X$.

The boundary lies between radii $cY,CY$, with radial answers
outside. Thus either $X\ge Y$ and $|p-o|\le CY$, or $X\le Y$
and $|p-o|\ge cY$. In both cases $D$ meets $B(o,CY)$, at $p$
or $p_D$, and $r_D=\Omega(\delta Y)$ since $|p-o|\le X+2r_D$.
This costs $O_\delta(d)$ by a grid per test, even if $p_D$ has
disappeared. Once the bridge ends no later division uses it.
For the small disks the initial line hit already covers every use.
After attachment all winners on one side go together under a new
mask.

\section{Price thresholds and the size of a refinement}\label{sec:prices}

We now specify one epoch in full. Two thresholds control different
costs. The first, $d_i$, bounds the remaining depth of free items
and the price of each light disk used in the geometry.
The second, $s_i$, controls the lists. After the prescribed gap
cuts, the local regular labels spanning any one gap on a side
have total price at most $2s_i$. We choose each threshold by
minimizing the product of a price scale and a count.
We will bound these minima by averages.

After fixing the geometric constants we choose $\delta,m$ for
bridges and matching. We then take positive integers $T,H$ and a
power of two $L\ge 2^{H+T+10}$, and put $M=L^2$. The choices
available in epoch $i=1,2,\ldots$ are
\begin{equation}\label{eq:windows}
 D_i=W L^{-i},\quad b_i=2^{-H}D_i,\qquad
 d_i\in\{2^{-j}D_i:0\le j<H\},\quad
 s_i\in\{2^j d_i:0\le j<T\}.
\end{equation}
The thresholds are common to all parents. We stop after the first
epoch with $D_i$ at most the minimum price.

\subsection{The two threshold choices}

We keep one copy of each free disk per atom. Within an atom the
signs of all relevant masks partition the demands into parts,
each with a single history in each version. These parts specify
where to pay for a disk. The lists and free copies remain common.
If several parts of a piece in one version request the same disk
at a step, we pay for it only once in that piece.

\paragraph{The threshold for free items.}
In each parent we simulate the grouping of \secref{mesh} through
all $H$ thresholds $d$ in decreasing order, continuing the same run.
Let $N_i(d)$ count, over all parents, the groups taken down to $d$
and the heavy entries there. A heavy entry is a free copy of price
at least $d$ or an old attachment of price at least $d$ with a
winner in this parent. Grouping uses accounting weight, with any
leftover items of activated disks retired only at the end of the
chosen prefix. We choose $d_i$ minimizing $d N_i(d)$, set
$N_i=N_i(d_i)$, and use only the groups through $d_i$.

We buy the heavy free copies. Every free disk of accounting weight
at least $d_i$ belongs to a selected group by its actual item.
We use the guards of the groups, attaching the remaining actual
members. Purchases of free disks and guards apply throughout the
parent. Old heavy attachments and the forced payments specified
below apply only in mask parts where the labels have winners.
We select these parts before the removals and remove all demands
covered by the purchases there. Past comparisons remain in force
even when a label is no longer needed. The remaining free depth,
counting all remaining items, is at most $d_i$.

The sites are those for groups and guards, the old ring center
and mask intersections, and separately those for the old boundary
and the newly purchased disks on each mask part. For the boundary
argument of \secref{mesh}, each history is a conjunction of its
geographic tests, half-planes and disk exteriors. If a mask becomes
constant on the remaining demands, the test of the surviving part
stays in its region. Removed points never return.

We construct charts, panels and orders through the visit cuts of
\lemref{visit}. The history and wall purchases apply throughout
each chart. A subsequent transverse cut makes purchases only in
the part being divided, while retaining the full reference graphs
and charging free costs on the entire cut. For the last simultaneous
cuts the interval rule of \lemref{cut} applies.

In any batch of prescribed gaps we divide recursively at the median
gap on one side first, then on the other side in the resulting parts.
This gives a linear number of cuts and logarithmic depth. Each
prescribed division of the original order persists even if the
labels that prompted it disappear. We record exposure as in
\secref{pairs}.

\paragraph{The threshold for local labels.}
On each side we consider just the local regular labels and simulate
the selection of gaps through the $T$ thresholds $s$ in decreasing
order. Whenever the remaining labels spanning a gap weigh at least
$s$, we prescribe a cut there and set those labels aside for this
simulation. With $B_i(s)$ the cumulative cut count through $s$
over all parents, we choose $s_i$ minimizing $s B_i(s)$, set
$B_i=B_i(s_i)$ and implement the cuts through $s_i$.

The local depth is now at most $s_i+d_i\le2s_i$. The unselected
labels contribute at most $s_i$. If two selected labels still
local spanned one gap, one would bracket the other. By nonalternation
its surviving brackets already surrounded all occurrences of the
inner label at simulation. The prescribed cut for that inner label
would have separated the brackets. Thus at most one selected letter
contributes. The bound persists under further cuts and deletions
within the epoch.

\subsection{Balancing the work of the next epoch}

To control the size of each child we assign mass to a finite set
of positions. For the first two types of marks below we use the
successive maximum-weight groups of \secref{account}, allowing
singletons. Let $Z_i$ be the total mass.
\begin{enumerate}
\item In each parent the groups of remaining free items have a
common point per group. We mark an item $e$ of group $C$ at a
surviving demand of its disk with mass $v_e m(C)/d_i^2$, using the
same demand for all items of the disk. Disks covering no surviving
demand are discarded.
\item In each list of local regular labels the groups span a common
gap. Both extreme markers of each member receive mass $w_e m(C)/s_i^2$
each.
\item For every other live label both extremes on each side receive
$w_e^2/d_i^2$ each.
\item For a newly attached exceptional label on at least three sides
we add a unit at each of these extremes. Its payment is compulsory
next epoch in every mask part where it still has a winner.
\end{enumerate}

At any position the mass of the free marks is bounded by actual
free depth and the sum of the item weights per disk. For the other
marks the bound follows from disjointness of the strict cells and
the local depth bound. The marks persist through deletions.
We apply the balancing cuts of \lemref{cut} until every part has
mass at most $M$. Since each child of a split has mass $\Omega(M)$,
there are $O(Z_i/M)$ cuts, with depth logarithmic in two plus the
initial mass in the part.

This finishes the preliminary cuts. We apply \secref{align} with
$d=d_i$, $s=2s_i$. First we choose the new pairs, cut into zones,
fix the snapshot sublists and trim them once. We then determine
the continuing bridges and make the aligned cuts, keeping the
ranges even after purchases. After choosing the fresh lines and
bridge requests we join the orders, make the common subdivision
and its purchases, and assign the tracks in each version.

A descendant receives an interval of the marked positions on each
side, even counting markers deleted in the meantime. Both straight
cuts and \eqn{slice} are monotone tests on the whole trace by
their slope bounds. In a ring we keep the designated sectors
even for a vacated ray. In an interval of a word, at most one
letter occurring there has both extremes outside. Two would
alternate, using the second on the left and the first on the
right. Consequently each final atom has $O(M+1)$ forced obligations.
Their total number is linear in the numbers of marked and final
sides. This follows by applying \lemref{visit} at both observations
for labels of degree at least three and counting at most two final
incidences otherwise. Each payment has price below $d_i$.

\subsection{Restarts of free items}

Let $Q_0=1$. In epoch $i$, $Q_i$ counts incoming atoms, charts,
rails, prescribed gaps, cuts, zones, interval and strip descriptions
in all versions, common endpoints and outgoing atoms. A test counts
once even if many paths use it. Individual markers, balancing marks
and internal interpolation breakpoints do not enter $Q_i$.

We apply the flags of \secref{past} to the chart and all tests on
the path to each child. An actual geographic split flags all
continuing descendants of a free copy, even if purchases later
empty one branch. In type P the split occurs only after the central
purchases. For flagged copies we double $v_D$ once per path in
this epoch and restart all remaining items at their new weights.
Removed items stay removed.

For an unflagged copy, an auxiliary item restarts at unchanged
weight if its support meets a geographic boundary along the path
other than the type P central division. Masks play no role here.
Since the support contains the actual disk, a common point of a
group continuing without restart takes the same geographic tests
as every member's demand. We can check the first boundary from
the demand, ignoring old clipping and deletions. Only the type P
division permits two answers. Thus such a group continues into
at most two children.

\paragraph{Total weight at restarts.}
The new accounting weight of flagged starts and individually
restarted items totals $O(d_i Q_i)$. At the basic partitions we
charge each split incidence from the corresponding chart or chamber
by the first boundary on a segment between demands. The bounds
are \lemref{short}, \lemref{ray} and the type P estimate. Within
a panel we charge each branching at its cut, using the intervening
thresholds in the final subdivision. The first flag and one charge
per further branch suffice for all final copies. The doubling occurs
just once and all items together cost less than four times the
actual item's weight. A final endpoint used on both sides costs
at most twice. An individually restarted item on an unflagged path
needs just one hit.

Writing $F=\sum_i d_i Q_i$, we have
\begin{equation}\label{eq:starts}
 \text{total weight of item introductions}=O(W+F),\qquad
 \sum_{\text{exceptional activations}}v_D=O(F).
\end{equation}
An activation is an attachment or a direct purchase while free.
The second bound follows by charging the last flagged start.
No branching can follow it without another flag. Moreover $v_D$
dominates $w_D$ times the number of earlier flagged epochs on
this history.

\paragraph{Copies without their marks.}
On a path to a balancing part with $h$ transverse tests, free copies
reaching the part but missing their chosen free mark there have
total weight $O((1+h)d_i)$. Each crossed a basic boundary or one
of these cuts, even if the marked demand was later deleted. Both
demands were present at marking. In a final atom of the part we
may use \emph{all} marks of the part for an upper bound, even
those assigned to other atoms. Each item reaches that final atom
at most once and at most doubles.

\subsection{Local and global description bounds}

Let $h(A)$ count the tests and local purchases on a path to an
atom $A$ within its birth epoch, after restriction of the old
boundary and initial payments to its chart. These restrictions
have bounded complexity per mask part. We claim that
$h(A)=O_m(1+\log L)$, that the work per incoming atom through
creation of the strips is $\operatorname{poly}_m(L)$ in
descriptions, and that
\begin{equation}\label{eq:size}
 Q_i\le C_m\left((1+\log L)^2Q_{i-1}+N_i+B_i+Z_i/M\right).
\end{equation}
Here $C_m$ is independent of $T,H,L$.

\paragraph{The first simulation.}
We assume inductively just $h(A)\le L$ for the incoming atoms.
In one of them put $D'=d_{i-1}$ and $S'=s_{i-1}$, both $W$ at
the root. By \eqn{windows} both are at most $L^2 b_i$. For
arbitrary disjoint groups of free items in this atom,
\[
     \sum_C m(C)^2=O\big((M+(1+h(A))^2)(D')^2\big).
\]
For members marked in the preceding balancing part this follows
from its mass bound $M$ and the individual allocation in
\secref{account} applied to each subgroup, allowing a factor four
for doubling. For missing members we square the total weight in
the preceding local observation. We combine the bounds using
$(x+y)^2\le2x^2+2y^2$. At the root it suffices to square the
total item weight. As each simulated group has mass at least $b_i$,
there are $O(L^6)$ of them with total weight $O(L^6 d_i)$.
The singleton bound gives the heavy free count.

For old labels the squared prices sum to $O((M+1)(S')^2)$ by
the preceding extreme marks, allowing one missing pair of extremes
per side. This bounds the heavy count by $O(L^6)$ as well. There
are $O(M+1)$ forced payments. Within each mask part the actual
old boundary has $O((1+h(A))^2)$ pieces by the arrangement of
the additional lines and circles after the last chart restriction.
Newly purchased disks separately require only linearly many sites.
Thus $O(L^6)$ bounds the initial chart work in this parent.

\paragraph{The second simulation and balancing.}
Consider disjoint gap groups just before the second simulation.
Their subgroups of old local letters already spanned gaps of
the old marked lists, since deletions and reversals preserve
the brackets backwards. These subgroups are disjoint because
the letters stayed local. The preceding marks again give
$O((M+1)(S')^2)$ on the sum of their squared masses. For new
labels we square their total price $O(L^6 d_i)$. Dividing by
$d_i^2$ gives $O(L^{12})$ simulated gap groups and also bounds
the mass of local marks after these cuts. The free marks satisfy
the item estimate. For the remaining marks we allow two incidences
per label by squared prices and apply \lemref{visit} for all higher
degrees, including unit marks. With \lemref{bundles} this gives
a bound of $O(L^{12})$ through balancing and zoning.

\paragraph{Work on intervals.}
To bound how far a change can propagate, we form a graph on the
preceding atoms. Two are adjacent if a slab of any version meets
both or a common link joins positions in the two atoms. Here we
use the map pieces on the common intervals and retain even
empty parameter intervals. The common subdivision bounds the
degree of the graph in terms of $m$ alone.

New maps stay inside a parent. Restricting old maps sends an
endpoint at most one edge. Opening strips at the marked positions
then works within the preceding slabs, where required ties are
internal. No further restriction of the common maps is needed.
By \lemref{match}, each joining round can propagate a description
only along boundedly many steps of bounded paths, each step moving
at most one edge. There are boundedly many rounds. Thus the work
before common subdivision is polynomial in $L$ for fixed $m$.

\paragraph{Depth and total size.}
The number of final thresholds needs no local bound. Only two of
them with their purchases affect a path. All other cuts occur in
constantly many batches of logarithmic depth in the local counts
or mass. Consequently $h(A)$ on output is $O_m(1+\log L)\le L$
for large $L$, closing the induction.

Globally the sites cost $O((1+\log L)^2 Q_{i-1}+N_i)$ including
forced payments. The charts and visit cuts are linear in sites
plus parents, the next two batches cost $O(B_i+Z_i/M)$, and the
remaining operations increase the count including old descriptions
by only a factor depending on $m$. This proves \eqn{size}.

\section{Proof of the partition theorem}\label{sec:finish}

We first bound the cost of maintaining the lists, including the
expense of new copies when a list splits. This will let us bound
the cost of the geometric operations. Finally we count actual
payments in one version and turn its pieces into a partition tree.

\subsection{The price of the lists}

In addition to $F=\sum_i d_iQ_i$, write $E=\sum_i s_iQ_i\ge F$.
All sums here are finite. We count the price of each attached
label once initially and once per extra nonempty list when it
branches, ignoring masks. We claim that exceptional labels cost
$O(F)$ and regular labels cost $O(W+E)$ in this count.

\paragraph{Exceptional labels.}
We observe the lists at marking and at the final subdivision.
Newly forced labels cost $O(F)$ even counting final incidences.
Every other exceptional label starts on at most two lists at its
first marking. We treat these as separate letter births. Their
descendants cannot merge on one side by \lemref{transfer}.
We apply \lemref{repeat} with two multiway steps
per epoch, from the previous final lists to marking and from marking
to the final lists. By \lemref{transfer} these are interval
restrictions up to reversal and deletion, with total arity $O(Q_i)$.

For each letter $a$ we include in $P_a$ both steps of every flagged
epoch before attachment. A prior split of an enclosed letter requires
such a flag by \lemref{protect}, allowing the first step in the
epoch of birth as the one exception. By \eqn{starts}, even twice
the weight of all these records and initial letters is $O(F)$.
This proves the claim for exceptional labels.

\paragraph{Regular labels.}
Each regular label has a unique free lineage, so the initial prices
sum to at most $W$. We allow each label one extra list for its first
binary separation up to pair selection. This allowance expires at
that separation, even if one side disappears. At the visit step
\lemref{visit} bounds all higher degrees. For previously exposed
labels we charge each additional child to a gap between the
surviving intervals of the old side. Disjoint spans cost at most
$d_i$ per gap.

Each further cut costs at most $d_i$ per side for extra parts of
already exposed labels, reading the final cuts in order on surviving
entries. The degree bound applies again at pair selection. After
selection even first separations cost at most $2s_i$ per side per
cut by local depth. Thus all additions beyond the allowances,
including releases in \secref{align}, cost $O(E)$. New real requests
total at most $W$, since each regular label requests just once.

\subsection{Summing the costs of refinements}

We will prove
\begin{equation}\label{eq:means}
 \sum_i d_i N_i=O((W+E)/H),\qquad
 \sum_i s_i B_i=O(W/T),\qquad
 \sum_i d_i Z_i=O(W+E).
\end{equation}
The first two estimates use the minimum choices of the thresholds,
and the third uses the mark allocation. We include the unused
portions of both simulations in the analysis.

\paragraph{Groups of free items.}
For the first simulation we apply \lemref{items} with threshold
$b_i$ and depth bound $d_i$. The ratio follows from \eqn{windows}
and the two-child condition from the restart rule. By \eqn{starts}
and \eqn{tail}, the simulated groups weigh $O(W+F)$ in total.

A group first taken at $d$ contributes at most $2d$ to the sum
of $d' N_i(d')$ over the candidate thresholds $d'$. A heavy entry
contributes at most twice its price over its entire lifetime since
the eligible thresholds are distinct dyadic terms. We use
\eqn{starts} for free copies and the list count above for
attachments, continuing a count along just one child at a branch.
Averaging over the $H$ candidates gives the first estimate.

\paragraph{Groups of local labels.}
For the second simulation we apply \lemref{gap} to local regular labels,
retiring them at first separation. The threshold in that lemma is
$d_i$, with $U=2^T$. Prices are below $d_i$, every simulated
group weighs at least $d_i$, and the final depth is at most
$2s_i\le 2^T d_i$. The ratio holds by \eqn{windows}. The
hypothesis on new letters is \eqn{late}, following the chosen
position from observation through all subsequent cuts, including
those in this epoch. Thus the simulated groups weigh $O(W)$ in
total with a constant independent of $T$. Averaging over the $T$
candidates gives the second estimate.

\paragraph{Mass of the marks.}
For free marks the sum of squares from \eqn{tail} applies with
threshold $d_i$ in \lemref{items}. For local marks we use threshold
$2s_i$ and $U=1$ in \lemref{gap}, again by \eqn{late}. For the
remaining price marks we sum $w_D^2/d_i$ along a continuing count
while light. This is at most $2w_D$ by the geometric decrease of
$d_i$. Unit marks contribute $O(F)$ by \lemref{visit}. This gives
the third estimate.

Multiplying \eqn{size} by $s_i$ and summing, we can now use
\eqn{means}, together with $s_i/s_{i-1}\le2^{H+T}/L$ and
$s_1\le2^T W/L$, to obtain
\begin{equation}\label{eq:absorb}
 E\le C_m\left(\frac{2^{H+T}(1+\log L)^2}{L}
       +\frac{2^T}{H}+\frac1T+\frac{2^T}{M}\right)(W+E).
\end{equation}
For fixed $m$ the coefficient of $W+E$ can be made arbitrarily
small by taking $T$, then $H$, then $L$ sufficiently large.
Moving its contribution from $E$ to the left makes $E/W$ as
small as desired.

\subsection{Payments in one version}

In a fixed version all geometric purchases of light leaders cost
$O(F)$, allowing eight previous mask parts and two current tracks
per operation. Forced payments cost $O(F)$ using the preceding
threshold. Flagged free copies, including those used as guards,
and exceptional attachments also cost $O(F)$ by \eqn{starts} and
the list count with the same bounded multiplicity.

For each remaining disk let $n_D$ count its direct unflagged
purchase while free, including as a guard, or its heavy payments
after regular attachment. Let $e_D$ count the extra lists beyond
the two allowances above. For a late first separation or a first
separation of higher degree, we count all extra children. Thus
$\sum_D w_D e_D=O(E)$. Let $I_D$ indicate a mask division while
free, a rejected real request or a charged release on this history.
We claim that
\[
                     n_D\le 1+15 I_D+23 e_D .
\]
A free purchase has at most eight copies. All heavy payments occur
in the same epoch and only in parts with winners. There are at most
$2+e_D$ terminal lists, giving $n_D\le8(2+e_D)$. This proves the
claim unless $I_D=e_D=0$.

In that case all relevant demands stay in one piece until activation.
After attachment the set of winning demands can only shrink. On
one side they go together to a slab, since a mask separates only
distinct rays. After a first separation, if both sides are still
needed, the two designations are tied and their carriers lie in
their respective common intervals. Thus both sides go to the same
slab. Intersecting with the preceding piece keeps the winners
together. Losing an entire end is harmless since another branching
would increase $e_D$. So there is at most one payment.

By \secref{align} the real releases cost $O(E)$, and the mask
losses are covered by line hits, radial discrepancies and bridge
rejections. Averaging over the versions and applying \lemref{match}
to both kinds of requests gives a version of price at most
\begin{equation}\label{eq:price}
 W+C\delta W+\frac{C(1+\log(1/\delta))}{m}W+C_\delta E .
\end{equation}
Choosing $\delta$ small, then $m$ large and finally applying
\eqn{absorb} gives price at most $(1+\eps)W$.

\subsection{From pieces to a binary partition tree}

We use the version just obtained. A piece after an epoch lies in
one slab, hence meets only boundedly many atoms. Within an atom
its earlier slab choices select among at most eight mask parts.
Each part has bounded boundary complexity by the local bound in
\secref{prices}. To describe a union of faces by the tests of
\secref{intro}, we add vertical lines through endpoints, crossings
and vertical tangencies. Within each resulting strip we can test
height relative to any semicircle by a circle and a line through
its center.

We make the purchases through creation of the next strips in
one step, removing just the specified subsets. The counts and the
preliminary descriptions are bounded locally. A winner can determine
the part for a purchase without requiring a test for ownership.
Before the final thresholds we partition by strips, only boundedly
many of which meet this piece. In a two-track zone the chosen
line assigns points to tracks even where the tracks will agree
in slab.

A single strip may require many slabs. We separate them by
successive binary divisions into consecutive rank intervals
without cutting ties. A consecutive interval is a difference of
prefixes and uses boundedly many row intervals by \lemref{match}.
Each is described by its extreme cuts in \lemref{cut}, possibly
with a mask, intersected with the preliminary tests and the preceding
piece. Only now, within each slab, do we make the purchases for
the two bounding thresholds of each common interval. There are
boundedly many by \secref{align}. These are exactly the pieces
and costs counted above.

At the last epoch every surviving demand has either its original
owner free or an attached winner by \lemref{history}. All remaining
points are therefore paid for. After omitting empty parts we use
the binary conversion of \secref{table}. It remains to quantify
the resulting width.

\subsection{Dependence of the width on the accuracy}

Recall $q=2+\lceil1/\eps\rceil$ and $\exp_j(x)$ from \secref{intro}.
In \eqn{price} we take $\delta$ a sufficiently small constant times
$1/q$ and $m$ a sufficiently large constant times $q\log q$,
rounded up. The only growth in $C_\delta$ comes from the radial
grids for disks of radius $\Omega(\delta Y)$ meeting a ball of
radius $O(Y)$. A grid of spacing a small constant times $\delta Y$
uses $O(\delta^{-2})$ points. Thus it suffices to achieve
$E/W\le\nu$ for $\nu$ a sufficiently small constant times $q^{-3}$.

We track two different factors in the size analysis. By
\lemref{match}, $R_m=m^{O(m)}$ bounds the path lengths, tie sizes
and numbers of intervals in a prefix. A round subdivides a
description or an endpoint only polynomially many times in $R_m$
and $m$, and there are $O(\log m)$ rounds. The mark bounds $C_m$
and $B_m$ of \secref{align} can also be taken polynomial in $R_m$
and $m$, since the marks require just one image and preimage step.
We may therefore bound the global growth factors, the degree
of the graph on preceding atoms and the propagation distance by
\[
                      P_m=2^{O(m\log^2 m)}.
\]
The number of preceding atoms that can affect one local count is
at most $(1+P_m)^{1+P_m}$. Hence, after increasing the absolute
constant in $P_m$, the local count before the final thresholds is
at most $2^{P_m}L^{O(1)}$ by \secref{prices}.

Only the logarithm of this local count enters the depth of the
batches of cuts. In particular the depth is $O(P_m+\log L)$.
The square of the depth bounds the number of pieces of an inherited
boundary. Thus after another increase of the constant in $P_m$,
the coefficient $C_m$ in \eqn{size} and \eqn{absorb} is at most
$P_m$. This distinction between the local count and its logarithm
is what limits the number of exponentials in the width bound.

We choose $T,H,\log_2 L$ successively as sufficiently large constant
multiples, rounded up, of
\[
                    P_m/\nu,\qquad 2^T P_m/\nu,\qquad H+T+P_m .
\]
These choices give $L\ge2^{H+T+10}$ and make the coefficient in
\eqn{absorb} at most $\nu/2$, which gives $E/W\le\nu$ for $\nu\le1$.
In particular $T\le\exp_1(q^{O(1)})$, $H\le\exp_2(q^{O(1)})$
and $L\le\exp_3(q^{O(1)})$. The arrangement descriptions, unions
of row intervals and binary conversion above increase the local
bounds only polynomially. This gives $B\le\exp_3(q^{O(1)})$ and proves
\tref{tree}, completing the proof of \tref{ptas}.\qed

\section{Conclusion and open problems}\label{sec:conclusion}

For disks of arbitrary radii and prices, the partition theorem
allows a cut to put distant parts of the plane in the same child.
This freedom lets the dynamic program keep the points served by
an expensive disk together while paying little for the disks
that occur in more than one leaf.

The most immediate question is how small the width can be.
Can every cover admit a tree of price at most $(1+\eps)W$ and
width polynomial in $1/\eps$? Such a bound would give a running
time of $n^{(1/\eps)^{O(1)}}\operatorname{poly}(N)$ for
$0<\eps\le1/2$. The large loss in our analysis occurs when we set
the ranges of the two price thresholds successively.

A second question is how far the partition theorem extends.
The lifting in \secref{intro} gives a restricted family of
halfspaces in three dimensions. Can one coordinate the orders
for arbitrary halfspaces, with weights on the points chosen to
hit them? This would also cover weighted hitting of planar disks
by candidate points lifted to the paraboloid. For weighted cover
by pseudodisks, a different obstacle is the use of circular
geometry to compare the directions of a guard and an attached
disk. An analogue of this comparison would be a step toward
extending the method beyond disks.

\section*{Acknowledgment}
OpenAI's ChatGPT and Codex were used to develop the proofs and prepare the manuscript.

\clearpage
\pdfbookmark[1]{References}{bibliography}

\clearpage
\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix~\thesection\quad #1}{}}
\newcommand{\one}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\section{Applications of the partition theorem}\label{sec:applications}

The partition theorem controls the cost of a cover after we divide
its points among leaves. This remains useful when only some points
need service, and when we wish to control the use of each disk
separately. Throughout the appendix the data are nonnegative
rationals, except for the coordinates, which may have either sign.
The accuracy parameters $0<\eps<1$ and $\eta>0$ are fixed rationals.
We assume $P$ is nonempty and keep $n=2+|P|+|\D|$.

\paragraph{Credit for a partial cover.}
For $S\subseteq\D$ let $Z(S)$ denote the points of $P$ covered by
$S$. We add a disk of radius and price zero at each point outside
$Z(S)$ and apply \tref{tree} with accuracy $\eta>0$. Each added
disk can serve only its own point. Thus, if we interpret
such a leaf as a \emph{skip}, the real leaves partition exactly
$Z(S)$ and use only disks of $S$. Their total price, with repetitions,
is at most $(1+\eta)\sum_{D\in S}w_D$.

When searching over trees we can allow any singleton to be skipped.
A real leaf earns credit only for points in its region. Buying the
distinct real disks may cover additional points, but the tree never
credits a point twice.

\subsection{Maximum coverage under a budget}\label{sec:budget}

Each disk $D$ has a cost $c_D$, and each point has a value. We seek
a family of cost at most a given budget maximizing the total value
covered. For disks, Bhore, Chan and Manurangsi~\cite[Corollary~3.4]{BCM}
give a $1-1/e+\Omega(1)$ approximation for the budgeted problem.
We write $\opt$ for the maximum value.

\begin{theorem}\label{thm:budget}
A deterministic polynomial-time algorithm covers value at least
$(1-\eps)\opt$ without exceeding the budget.
\end{theorem}

\begin{proof}
Assign each point covered by an optimum to one of its disks.
We enumerate all affordable sets of at most $h=\lceil2/\eps\rceil$
disks. One guess contains exactly the $h$ optimum disks of largest
assigned value, or the whole optimum if smaller. For each guess we
buy its disks and remove the points they cover. If no points remain,
we are done with that guess. If the remaining budget $b$ is zero,
we take all remaining zero-cost disks.

Consider the correct guess with $b>0$. To make room for repeated
charges we reduce the remaining optimum cost to at most
$(1-\eps/2)b$. Deleting an $\eps/2$ fraction of every positive-cost
disk in the remainder suffices and loses at most $\eps\opt/2$ in
assigned value. By fractional knapsack, deleting in increasing order
of assigned value per unit cost does at least as well, with at most
one fractional disk. Deleting it in full loses at most another
$\opt/h$. The total loss is at most $\eps\opt$, since every point
assigned to a surviving disk remains covered.

With $\eta=\eps/4$ the retained family on the remaining points has
a tree of price at most
\[
          (1+\eta)(1-\eps/2)b\le(1-\eps/4)b .
\]
We set $K=\lceil4n/\eps\rceil$ and charge a real leaf
$\lceil Kc_D/b\rceil$ units. Skips are free. The rounded cost is at most
$(1-\eps/4)K+n\le K$ since the tree has at most $n$ leaves. In the table of \secref{table}
we maximize credited value for each region and allowance up to $K$,
trying all leaves and all divisions of the allowance at each split.
The distinct disks returned by the table cost at most $b$. The best
result over the guesses has the claimed value.
\end{proof}

\newpage
\subsection{A linear program for all disk prices}\label{sec:treelp}

A tree that is cheap for one choice of prices may use an individual
disk many times. We show that, by mixing trees, we can simultaneously
bound the expected number of uses of every disk. We first describe
the linear program that represents such mixtures.

\paragraph{Flows on the table.}
Fix a nonempty domain $U\subseteq P$ and width $B(\eta)$. The
states are the nonempty regions on $U$, with root $U$. Each action
either assigns a containing disk, skips a singleton when allowed,
or splits the region into two nonempty child states as in
\secref{table}. In a version with integer allowances, the state also
specifies its allowance, a split distributes it between its children,
and a leaf may leave some unused. We use a prescribed root allowance.

Following the dynamic programming formulation of Martin, Rardin
and Campbell~\cite{MRC}, we give each action $a$ a variable
$f_a\ge0$. Let $\mathcal O(s)$ be the actions available at state
$s$ and $\mathcal I(s)$ those producing $s$ as a child. For root
supply $t\ge0$ we require
\begin{equation}\label{eq:flow}
 \sum_{a\in\mathcal O(s)} f_a
     =t\,\one_{\{s\text{ is the root}\}}+
        \sum_{a\in\mathcal I(s)} f_a
                 \qquad\text{for each state }s.
\end{equation}
A tree gives a unit flow through its actions. Conversely, if $t>0$, we trace a positive
action from the root and continue at both children of every split.
Since siblings are disjoint and regions strictly shrink, no state
occurs twice in the resulting tree. We subtract from each chosen
action the smallest flow among them and reduce $t$ by this amount.
This preserves \eqn{flow} and eliminates at least one positive action.
When $t=0$, acyclicity forces the residual flow to vanish. Thus a
unit flow describes a distribution on trees, recoverable in polynomial
time. In fact, at most one extraction per action is needed, and
all flow updates preserve a common denominator. By \secref{table} the formulation has polynomial size for fixed
$\eta$ and polynomially bounded integer allowances.

\begin{lemma}\label{lem:simultaneous}
For fixed $\eta>0$ and every $S\subseteq\D$ we can compute in polynomial time a
distribution on trees of width $B(\eta)$ crediting exactly $Z(S)$
with real labels in $S$, such that if $m_D(T)$ counts leaves of $T$ using $D$, then
\[
              \mathbb{E}\,m_D(T)\le 1+\eta\qquad(D\in S).
\]
\end{lemma}
\begin{proof}
For $S\ne\varnothing$ let an adversary choose a disk of $S$ and
charge us the number of leaves using it. Against every rational distribution
of the adversary, the probabilities serve as prices of total one.
The partial cover construction gives a tree with expected charge at
most $1+\eta$. The same holds for real distributions by continuity,
since the minimum charge is the minimum of finitely many linear
functions. The finite minimax theorem gives one distribution on
trees with this guarantee against every disk. This is the same
principle as in randomized metarounding~\cite{CV}.

We find the distribution by solving \eqn{flow} on $P$ with $t=1$,
no allowances, real labels restricted to $S$ and skips permitted only
outside $Z(S)$. We bound the total leaf flow for each $D\in S$ by
$1+\eta$ and decompose the flow. For $S=\varnothing$ the construction
uses only skips.
\end{proof}

If $S$ is an inclusion-minimal cover of $Z(S)$, each disk $D\in S$
has a point that no other member covers. Hence $m_D(T)\ge1$ in every
tree in the distribution. In particular, for each such disk the
probability that a random tree uses it twice or more is at most
$\mathbb E[m_D(T)-1]\le\eta$.

\newpage
\paragraph{The relaxation.}
Let $\mathcal C$ be the convex hull of incidence vectors of covers
of $P$ plus the nonnegative orthant. In \eqn{flow} on $P$, set
$t=1$, allow every disk and prohibit skips. Write $m_D(f)$ for the
sum of the leaf variables using $D$. Let $\mathcal L_\eta$ be the
projection onto $x$ after imposing
\[
               m_D(f)\le(1+\eta)x_D\qquad(D\in\D).
\]
This formulation is independent of the disk prices.

\begin{corollary}\label{cor:extended}
For fixed $\eta>0$, the polynomial-size linear program above satisfies
\[
        \mathcal C\subseteq\mathcal L_\eta\subseteq (1+\eta)^{-1}\mathcal C .
\]
Its integrality gap is at most $1+\eta$ for every nonnegative price vector.
\end{corollary}
\begin{proof}
By \lemref{simultaneous} every cover vector belongs to $\mathcal L_\eta$,
which is convex and closed upward. Conversely, a unit flow decomposes
into trees. The mean incidence vector of their distinct disks belongs
to $\mathcal C$ and is bounded coordinatewise by $m(f)\le(1+\eta)x$.
This proves the second inclusion. For any prices we can return the
cheapest cover in the decomposition of an optimal flow.
\end{proof}

\subsection{Maximum sensor lifetime}\label{sec:lifetime}

An active sensor serves the targets in its disk. We seek the longest
schedule that serves every target in $P$ continuously. Switching is
free, and energy use is linear in active time. Berman et
al.~\cite[Theorem~3.1]{BCSZ} reduce lifetime maximization to weighted
sensor cover. Li and Jin~\cite[Section~9.2]{LJ} give a PTAS for equal
radii and unit batteries. The tree formulation also handles a choice
of modes and partial service.

\begin{theorem}\label{thm:lifetime}
Maximum lifetime admits a deterministic PTAS for arbitrary disk radii
and battery capacities. Each sensor may have a finite menu of nested
disks with arbitrary energy rates and use at most one mode at a time.
\end{theorem}
\begin{proof}
Each mode has its own disk label $D$ and rate $e_D$. We maximize
the root supply $t$ in \eqn{flow} without skips or allowances, subject
to the battery constraints
\[
     \sum_{D\text{ of sensor }i} e_D\,m_D(f)\le b_i
                            \qquad\text{for each sensor }i .
\]
The flow decomposes into trees of total
duration $t$. In each tree we keep only the largest disk used by
each active sensor. By nesting this preserves coverage, and the
retained rate is at most the sum charged for that sensor. Thus the
schedule respects the batteries and has polynomially many intervals.

Conversely, in any schedule we can aggregate the time spent in
each of the finitely many configurations of active modes. This
preserves service and energy use even with arbitrarily frequent
switching. We replace each configuration by the distribution of
\lemref{simultaneous} on its active modes, scaling its duration by
$1/(1+\eta)$. Each mode contributes at most its original energy to
the resulting flow. Taking $\eta=\eps$ thus gives at least
$1/(1+\eps)$ times the optimum lifetime.

We test first whether the zero-rate modes cover $P$. If so, one
such configuration runs forever, since the largest zero-rate disk
of each sensor suffices. Otherwise some target always needs a
positive-rate mode, so finite batteries bound the lifetime.
\end{proof}

If each target $p$ requires service for only a fraction
$\rho_p\in[0,1]$ of the horizon, we allow singleton skips and require
total real leaf flow crediting $p$ to be at least $\rho_p t$. The
same argument works since the distribution credits precisely the
original covered set and merging modes can only increase service.
The unboundedness test now uses only targets with $\rho_p>0$.

\newpage
\subsection{Partial cover with overlapping quotas}\label{sec:quotas}

A city might require service for a minimum number of residents
in each district and a separate minimum citywide. We allow overlapping
groups, different point values in each group and several resources.
Inamdar and Varadarajan~\cite{IV} study geometric partial
cover. Chekuri et al.~\cite{CIQVZ} and Bajpai, Chekuri and
Kulkarni~\cite{BCK} study multiple covering constraints in more
general set systems.

Let $C$ have a column per disk and $A$ a column per point. For
a family $S$ the resource use is $C\one_S$ and the vector of
group values is $A\one_{Z(S)}$, where $\one_X$ denotes an incidence
vector. Given budgets $b$ and quotas $q$ we want
\begin{equation}\label{eq:targets}
              C\one_S\le b,\qquad A\one_{Z(S)}\ge q .
\end{equation}
Thus one point can contribute to many quotas, but only once to each.
Write $k=\rank C$ and $r=\rank A$ for the ordinary matrix ranks.

\begin{theorem}\label{thm:trade}
For fixed $k,r$, there are deterministic polynomial-time algorithms
with either of the following guarantees.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every quota is met and resource use is at most $(1+\eps)b$.
\item Resource use is at most $b$ and group values are at least
$(1-\eps)q$.
\end{enumerate}
Either algorithm may instead report infeasibility only if
\eqn{targets} is infeasible. The number of rows can be part of the input.
\end{theorem}

For fixed row counts we can use those counts in place of the ranks.
The following observation handles dependent rows.

\begin{lemma}\label{lem:dominating}
In a nonnegative matrix of rank $s$ there are $s$ rows whose sum
dominates each row coordinatewise.
\end{lemma}
\begin{proof}
For $s>0$ take the rows of a nonsingular $s$-by-$s$ minor of maximum
absolute determinant. They span the row space. By Cramer's rule each
coefficient expressing another row in this basis is a ratio obtained
by replacing one row of the minor, so it has magnitude at most one.
Nonnegativity proves the claim. For fixed $s$ we find the minor by
enumeration. At rank zero the empty sum suffices.
\end{proof}

\paragraph{A single price for several budgets.}
We first prove part~(i). Each zero budget excludes the disks with
positive cost in that row. We remove those disks, drop the zero
budgets and divide each remaining row by its budget. We keep the
original ranks as upper bounds. With no positive quota the empty
solution suffices. If all remaining costs vanish, taking every
available disk settles feasibility.

Let $w$ be the sum of the normalized rows in \lemref{dominating}.
It dominates each cost row and satisfies $w(S)\le k$ for feasible $S$.

We can take $S$ to be a minimal cover of $Z(S)$, since
deleting redundant disks preserves every quota. In the tree for $S$
with skips outside $Z(S)$ each disk of $S$ must occur at least once
because it has a private point. Thus for $\eta=\eps/(2k)$ the
multiplicities $m_D$ satisfy
\[
       \sum_{D\in S}(m_D-1)w_D\le\eta w(S)\le\eps/2 .
\]
Since $m_D-1\ge0$, the same bound holds for the excess in each
normalized cost row. Thus the tree meets all quotas, uses at most
$1+\eps/2$ per budget, and costs at most $k+\eps/2$ in total.

\newpage
\paragraph{Cutting the tree into inexpensive parts.}
A fractional mixture of trees can meet the quotas even if none of
its individual trees does. We will buy the union of the trees used
in a mixture. To limit the extra cost we first divide the point set
into domains. Only a few domains will need several trees, and each
such tree will be cheap.

Put $\lambda=\eps/(6(k+r))$. We cut the witness tree from the leaves
upwards. A leaf with price greater than $\lambda$ forms a component
by itself. At any other node we join the node to the remainders
passed up by its children, taking just the node if it is a leaf.
The price of a component counts its original leaves. When this
price reaches $\lambda$, we finish the component and pass nothing
up. The root finishes any remainder. Apart from the isolated heavy
leaves, every component costs at most $2\lambda$ since the tree is
binary. All but possibly the root component cost at least $\lambda$,
so there are at most $1+(k+\eps/2)/\lambda$ components.

The domain of a component is the union of its original leaf regions.
Equivalently, it is the region at the top of the component minus
the regions at the tops of its immediate child components. Thus
we can guess all domains by enumerating a bounded number of regions
and a rooted tree on them. We discard empty domains and require the
others to partition $P$. We guess which domains are heavy leaves
and for each such leaf fix one containing disk with $w_D>\lambda$.
Call the other domains light.

\paragraph{Choices in a light domain.}
Intersecting the original tree with a domain and suppressing empty
branches and unary nodes gives a tree of width $B(\eta)$ \emph{on that
domain}. The same tests suffice on the restricted point set. Its
leaves are the original leaves of the component, of total price
at most $2\lambda$. With integer charges
$u_D=\lceil n w_D/\lambda\rceil$ and free skips it costs at most
$2n+n=3n$ units, since it has at most $n$ leaves. Conversely, any
tree within this allowance has scalar price at most $3\lambda$.

For each light domain we use \eqn{flow} with unit supply and allowance
$3n$. A real leaf contributes the true normalized cost vector of its
disk and the sum of the columns of $A$ for points in its region.
Skips contribute zero. Summing these vectors against the flows and
including the fixed heavy leaves, we require every quota and impose
a limit of $1+\eps/2$ on every normalized resource. The witness
proves feasibility for the correct guess. The number of guesses and
the LP size are polynomial for fixed $k,r,\eps$.

\paragraph{Rounding the mixtures.}
Given any feasible flows, we decompose each light domain's flow
into a polynomial list of trees. Keeping these lists, we solve for
a basic feasible mixture under the same cost and quota constraints,
with weights summing to one per domain. For $a$ light domains this
solution has at most $a+k+r$ positive weights. Indeed the cost
columns are images under the normalized cost matrix of vectors of
disk multiplicities. Similarly the quota columns are images under
$A$ of vectors of credited points. Thus the constraint rows together
with the $a$ mixture equations have rank at most $a+k+r$, and the
columns on the positive support of a basic solution are independent.

We buy the fixed heavy disks and every real disk in every tree of
positive weight. In each domain this covers at least the average
credit in every row. The domains are disjoint, so their credits add.
If a domain has $t$ positive weights $x_j$, the extra expense in
each normalized budget is at most
\[
                 \sum_{j=1}^t(1-x_j)3\lambda=3\lambda(t-1).
\]
Over all domains this is at most $3\lambda(k+r)=\eps/2$. Thus the
quotas hold in full and the total consumption in each row is at most
$1+\eps$. This proves part~(i).

\newpage
\paragraph{Keeping the budgets exact.}
For part~(ii) we apply the same preliminary checks and omit zero
quotas. Fix a feasible $S$ and assign each point it covers to one
of its disks. Let $G_{iD}$ be the value assigned to $D$ in row $i$
and $V_i=\sum_{D\in S}G_{iD}\ge q_i$. Since each column of $G$
is a sum of columns of $A$, we have $\rank G\le r$.
Set $\sigma=\eps/2$ and $\tau=\eps/(2(k+r))$.

A disk is large if $G_{iD}>\tau V_i$ for some $i$. There are at
most $r/\tau$ large disks. Indeed, divide each row of $G$ by
$V_i$ and apply \lemref{dominating}. The dominating sum has total
mass at most $r$, and exceeds $\tau$ in every large column.
We enumerate all guesses $F$ for the large disks without knowing
the assignment, discarding guesses that exceed any budget.

For the correct guess put $R=S\setminus F$ and $b'=b-C\one_F$.
Consider the following system, where subscripts restrict columns.
\[
  0\le z\le1,\qquad C_Rz\le(1-\sigma)b',\qquad
           G_Rz\ge(1-\sigma)G_R\one .
\]
It contains $z=(1-\sigma)\one$. At a vertex at most $k+r$
coordinates are fractional, by the rank of the constraints other
than the box bounds. Rounding down loses at most $(k+r)\tau V_i$
per row. Together with $F$ the retained disks cover at least
$(1-\sigma-(k+r)\tau)V_i=(1-\eps)V_i$ in each row.

This argument only establishes existence. For each guess we delete
the points covered by $F$ and apply part~(i) to the remaining disks
and points with tolerance $\sigma$, budgets $(1-\sigma)b'$ and
quotas $[(1-\eps)q-A\one_{Z(F)}]_+$, taking positive parts
coordinatewise. If no points remain, we accept $F$ when all
residual quotas vanish and discard the guess otherwise.
The retained disks outside $F$ meet these residual
requirements for the correct guess. Any success costs at most
$(1+\sigma)(1-\sigma)b'\le b'$ in addition to $F$. If every guess
fails, \eqn{targets} is infeasible. This proves part~(ii).\qed

\paragraph{Optimizing cost or coverage.}
Part~(i) of \tref{trade} with a single cost row gives a PTAS for
partial cover. For example, one quota row of ones asks us to cover
at least a prescribed number of points at minimum cost. The two
parts yield the following more general optimization guarantees.

\begin{corollary}\label{cor:optimization}
For fixed $r$ there is a deterministic PTAS for minimum-cost disk
cover subject to the quotas $A\one_{Z(S)}\ge q$, with every quota
met in full. For fixed $k,r$ and positive targets $q_i$ there is a
deterministic PTAS for maximizing $\min_i(A\one_{Z(S)})_i/q_i$
subject to $C\one_S\le b$.
\end{corollary}
\begin{proof}
In each case common-denominator scaling gives integer objective
values with polynomial bit length. For maximization we first divide
each row of $A$ by its target. In the minimum problem we bisect
between $-1$ and the cost of all disks, after checking that their
union meets the quotas. In the maximum problem the endpoints are
zero and one more than the scaled objective of taking all disks,
ignoring costs for this upper bound.

We keep a solution at the successful endpoint. A failure certifies
infeasibility at the tested value. A success yields the stated
approximation at that value. We replace the endpoint of the same
kind until the endpoints are adjacent. For minimization the failing
endpoint stays strictly below the integer optimum, so the final
successful endpoint is at most the optimum. The reverse holds for
maximization. This argument requires no monotonicity of the
algorithms' choices.
\end{proof}

\end{document}